%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[a4paper,left=28mm,right=28mm,top=28mm,bottom=29mm,headheight=15pt]{geometry}
\usepackage{newtxtext}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxmath}
\usepackage[scaled=.94]{inconsolata}
\usepackage{microtype,booktabs,enumitem,fancyhdr,xcolor,titlesec}
\usepackage{hyperref}
\definecolor{ink}{HTML}{19364E}
\definecolor{accent}{HTML}{006D6A}
\definecolor{muted}{HTML}{496173}
\hypersetup{colorlinks=true,citecolor=accent,linkcolor=ink,urlcolor=accent,
  pdftitle={Continued-fraction tails and the Hausdorff dimension of the critical Harper spectrum},
  pdfauthor={Yunkang Wang},
  pdfsubject={Mathematical physics, AI-generated research draft for independent review}}
\titleformat{\section}{\normalfont\Large\bfseries\color{ink}}{\thesection}{.75em}{}
\titleformat{\subsection}{\normalfont\large\bfseries\color{ink}}{\thesubsection}{.7em}{}
\titlespacing{\section}{0pt}{3ex plus .7ex minus .4ex}{1.5ex}
\titlespacing{\subsection}{0pt}{2ex plus .4ex minus .3ex}{.8ex}
\setlist{leftmargin=1.7em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\one}{\mathbf 1}
\newcommand{\bH}{\dim_{\mathrm H}}

\newcommand{\cR}{\mathcal R}
\newcommand{\cF}{\mathcal F}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\spec}{\operatorname{spec}}

\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\dn}[1]{\|#1\|_{\R/\Z}}
\newcommand{\win}[1]{[-#1,#1)}
\newcommand{\col}[1]{\begin{pmatrix}#1\end{pmatrix}}
\newcommand{\np}[1]{\mathfrak n_E\!\left(#1\right)}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}

\begin{document}
\thispagestyle{empty}
\noindent{\color{accent}\sffamily\bfseries\footnotesize MATHEMATICAL PHYSICS\hfill PRIVATE DRAFT 20 DEC 2026\enspace / \enspace REVISED 24 DEC 2026}
\par\vspace{4mm}
{\raggedright\color{ink}\bfseries\fontsize{23}{26}\selectfont
Continued-fraction tails and the Hausdorff dimension of the critical Harper spectrum\par}
\par\vspace{2.5mm}
\noindent{\sffamily\bfseries\color{ink}\large Yunkang Wang}\par
\vspace{.6mm}
\noindent{\sffamily\small\color{muted}School of Geological Engineering and Geomatics,
Chang'an University, Xi'an, China}\par
\vspace{1.7mm}
\noindent{\sffamily\footnotesize\color{accent}AI-generated research draft
\enspace\textbullet\enspace Independent verification pending}
\par\vspace{2.4mm}
\hrule height .5pt
\vspace{3mm}
\noindent\textbf{Abstract.}
We propose an alternative proof that replacing a finite continued-fraction prefix
preserves the Hausdorff dimension of the spectrum of the critical almost
Mathieu operator. This would imply constancy at Lebesgue-almost every frequency.
The proof compares pairs of orthogonal polynomials at return times of an
irrational rotation. A double-sine identity changes the frequency, and a
two-component recurrence on the Fourier side controls the error relative
to the size of the pair. At large continued-fraction entries, cancellation
in a two-step transfer restricts the part of a long solution that must be
sampled. A final projection estimate bounds the number of short intervals
needed to cover the inverse image of a small spectral interval.
The argument allows nonunique matches between energies.
\par\vspace{2mm}
\noindent{\color{muted}\small
\textbf{Status.} This manuscript records a proposed argument. It has not had an independent
expert review. Only specified algebraic and abstract sublemmas have been checked in Lean.
The argument here does not assign a numerical value to the almost-sure dimension.}
{\small\tableofcontents\par}
\vfill
\noindent{\small\color{muted}All frequencies below are irrational unless explicitly stated.
The theorem is independent of the choice of phase.}
\clearpage
\input{01-introduction}
\input{02-identities}
\input{03-frostman}
\input{04-scattering}
\input{05-pairing}
\input{06-regular}
\input{07-large}
\input{08-growth}
\input{09-covering}
\input{10-references}

\end{document}

%% file: 01-introduction.tex
\section{Statement and route of the proof}\label{sec:intro}

For $0<\alpha<1$ irrational and $x\in\R/\Z$, let
\[
 (H_{\alpha,x} f)_j=f_{j+1}+f_{j-1}
      +2\cos(2\pi(x+j\alpha))f_j,\qquad j\in\Z .
\]
Write $K_\alpha$ for the spectrum on $\ell^2(\Z)$ and
$D(\alpha)=\bH K_\alpha$. Minimality of the phase rotation and norm
continuity in $x$ give the same spectrum for every $x$.

\begin{theorem}[Main claim]\label{thm:tail}
If two irrational frequencies in $(0,1)$ have regular continued fractions
that agree after deleting a finite number of entries from each, then their
spectra have the same Hausdorff dimension. The numbers of deleted entries
may differ.
\end{theorem}

\begin{cor}\label{cor:ae}
There is a constant $\kappa$ such that $D(\alpha)=\kappa$ for
Lebesgue-almost every $\alpha$. With the estimates of
Becker--Jitomirskaya--Krasovsky \cite{BJK} and Qu--Wang \cite{QW},
$0<\kappa\le 1/2$.
\end{cor}

\begin{proof}[Derivation of the corollary]
The dimension is a measurable function. Indeed the matrix coefficients
of each polynomial in $H_{\alpha,0}$ are continuous in $\alpha$.
Uniform approximation on $[-4,4]$ gives the same assertion for continuous
functional calculus. Whether the spectrum hits an open interval can be
tested using a countable collection of nonnegative continuous functions
supported there, evaluated on the standard basis. This gives a Borel map
to the compact subsets of $[-4,4]$. Finite covers by open intervals with
rational endpoints suffice for testing the vanishing of Hausdorff measures
of positive order. Thus the dimension is Borel. Theorem~\ref{thm:tail}
gives invariance under the Gauss map. For completeness, an invariant
Borel set of positive Lebesgue measure has a density point in the
irrationals. In the continued-fraction cylinders shrinking to that point
the relative measure of its complement tends to zero. The inverse
branch onto each cylinder has derivative of modulus
$(q_n+q_{n-1}x)^{-2}$, of distortion at most four. By invariance the
complement therefore has zero measure on $(0,1)$. Apply this to rational
sublevel sets of $D$. The bounds follow from the cited theorems.
\end{proof}

The tail formulation attributed to Bellissard appears in the introduction
of \cite{BJK}. The almost-sure formulation is stated in \cite[Remark 1.2(i)]{QW}.
Both concern the underlying compact set. An assertion about the dimension
of a measure on that set would require its own argument. We use the
signed-sine representation advocated in \cite{BJK}, the two-sided solution
windows studied in \cite{QW}, and the sine-binomial expansion appearing in
\cite[Lemma 6.2]{LY}. We include the calculations needed here. In particular
the comparison across a change of frequency will be proved directly.

Zhan \cite{Zhan} gives an argument for almost sure constancy using
returns of the Gauss map. Liu, Lv, Qu and Wang \cite[Theorem~1.1]{LLQW}
state the same tail invariance as Theorem~\ref{thm:tail}. Their proof
compares gap heights and comb domains. Our approach uses orthogonal
polynomials, a double-sine identity and a possibly multivalued correspondence
between energies. We independently obtained the result and developed the
proof presented here before becoming aware of the related works cited
above~\cite{Zhan,LLQW}.

\subsection{Reduction to a single insertion}
Define
\[
 S(\alpha)=1-\alpha,\qquad L(\alpha)=\frac{\alpha}{1+\alpha}.
\]
Reflection or change of phase gives $K_{S(\alpha)}=K_\alpha$.
For $a\ge1$ one has $1/(a+\alpha)=L^{a-1}S L(\alpha)$, where maps act
from the right. It therefore suffices to compare $\alpha$ with
\begin{equation}\label{eq:modular}
 \alpha'=\alpha/\lambda,\qquad \lambda=1+\alpha .
\end{equation}
A prime on a frequency-dependent quantity indicates the latter model.
An ordinary derivative will have its variable displayed when there is
a risk of confusion.

Let $p_i/q_i=[0;a_1,\ldots,a_i]$ be the convergents, with
$q_0=1,p_0=0$. Corresponding convergents for $\alpha'$ have
$p_i'=p_i$, $q_i'=q_i+p_i$, since only $a_1$ increases by one.
For $q=q_i$, $Q=q_{i+1}$ and $p=p_i$ we use
\begin{equation}\label{eq:best}
 (q+Q)^{-1}<|q\alpha-p|<Q^{-1},\qquad
 \min_{1\le j<q}\dn{j\alpha}>(2q)^{-1}.
\end{equation}
Here $\dn{x}$ is distance to the nearest integer. Both inequalities follow
from the convergent error formula and best approximation of the second kind.
In particular the denominators grow at least at a Fibonacci rate.
All statements about consecutive denominators concern sufficiently large
indices, avoiding any initial repetition of $1$.

Call the frequency of \emph{finite type} if some finite $\tau\ge1$ and
$c_\alpha>0$ give
\begin{equation}\label{eq:type}
 \dn{j\alpha}\ge c_\alpha j^{-\tau}\quad (j\ge1).
\end{equation}
This is equivalent to $Q\le C_\alpha q^\tau$ for all consecutive
denominators. The property, with the same exponent after adjusting the
constant, is invariant under \eqref{eq:modular}. Section~\ref{sec:frostman}
proves directly that the dimension is zero outside this class.

\subsection{A common spectrum and a cut}
From now on $\theta=\pi\alpha$, and $y$ is an angle in radians.
Let $J(y)$ be the Jacobi matrix with zero diagonal and with edge $j$,
between $j-1$ and $j$, of weight
\[
 b_j(y)=2\sin(y+j\theta),\qquad s_j=b_j(0),\qquad J=J(0).
\]
It has spectrum $K_\alpha$ for every real $y$. To see the change of
representation, write $J(y)=A+A^*+B+B^*$, where
\[
 A e_j=-\ii\e^{\ii(y+(j+1)\theta)}e_{j+1},\qquad
 B e_j=\ii\e^{-\ii(y+(j+1)\theta)}e_{j+1}.
\]
The two unitaries satisfy $AB=\e^{2\ii\theta}BA$.
The phase average of the $00$ entry of $A^m B^n$ is zero unless
$m=n=0$, by the shift $m+n$ and phase exponent $m-n$. The same rules
hold for the phase multiplier and the shift in $H_{\alpha,x}$. The
phase-averaged spectral measures at $e_0$ therefore have the same moments
and agree by compact support. In each representation the support is the
common spectrum. Indeed a continuous nonnegative spectral test with
zero average has zero diagonal at every site and phase by covariance
and continuity, hence vanishes. This also proves the spectral assertion
without choosing a phase correspondence between the two representations.

The edge at zero is cut for $J$. Define $u_{-1}=0$, $u_0=1$, and
\begin{equation}\label{eq:jac}
 s_{j+1}u_{j+1}(E)+s_j u_{j-1}(E)=E u_j(E) \quad(j\ge0).
\end{equation}
The solution extended by zero to $j<0$ satisfies the full-line equation.
The basic observables at a position $r$ and a denominator $q$ are
\begin{equation}\label{eq:observables}
 B_r(E)=\col{u_r(E)\\u_{r-1}(E)},\quad
 S_l(E)=\sum_{j=0}^{l-1}u_j(E)^2,\quad
 W_q(E)=Q S_q(E).
\end{equation}
The weight uses the next denominator $Q$. It compensates for the size
of the edge $s_q$ in a Christoffel--Darboux identity. The subscript on $W$
always refers to a denominator.

\subsection{Why several estimates are needed}
Take $0<s<D(\alpha)$ and a probability $\sigma$ on $K_\alpha$ satisfying
$\sigma(B(x,t))\le C t^s$, supplied by Frostman's lemma \cite{Mattila}.
The letter $s$ without an index denotes the measure exponent.
The argument will apply also with $\alpha'$ as the source of the measure.
\begin{enumerate}
\item On a compact subset of positive $\sigma$-mass the solution masses
have uniform two-sided polynomial bounds. This gives a quantitative
estimate for Fourier mass near the cut of the dual equation.
\item We match energies so that the pairs $B_r$ at many near returns
of the rotation agree up to signs with a small \emph{relative} error.
This distinction matters when an individual pair is large.
The same target energy works at all the indicated positions and scales.
\item At a sequence of selected denominators we compare $\log W_q$
to $\log W'_{q'}$ with error $o(\log q)$. A long interval can be sampled
at its returns to a small arc. For a large jump of denominators we use
a second sampling estimate which only charges neighborhoods of the
zeros of a slowly varying sine.
\item Nearness at the target transfers back to the source by repeatedly
using the endpoint pairs and Christoffel--Darboux. Some steps require
more than one branch. A finite-dimensional projection and a Gram
matrix estimate bound their total cost. This proves the required
inequality for dimensions in either direction.
\end{enumerate}

Constants denoted by $C,c$ may change from line to line. They may
depend on the fixed frequencies and, where used, the chosen Frostman
set. A uniform factor $q^{o(1)}$ is bounded by $q^\epsilon$ for each
$\epsilon>0$ at all sufficiently large relevant denominators. In
two-sided comparisons the same convention applies to its reciprocal.
All energies in norm estimates are real.

%% file: 02-identities.tex
\section{Jacobi identities and finite windows}\label{sec:identities}

Write $d_n=\prod_{h=1}^n s_h$, $d_0=1$, $P_n=d_n u_n$ for $n\ge0$.
Thus $P_0=1$, $P_1=E$, $P_{n+1}=E P_n-s_n^2 P_{n-1}$.
The $u_n$ are orthonormal for the spectral measure $\mu$ of $J$ at
$e_0$, since $u_n(J)e_0=e_n$ by \eqref{eq:jac}. We write $u^{[l]}$
for the column $(u_0,\ldots,u_{l-1})^t$. Superscript $t$ denotes
transpose, including at complex angles. An identity involving a
polynomial in a band matrix can be read row by row on arbitrary
sequences.

\subsection{Two components and an addition law}

\begin{lemma}\label{lem:edge}
For $Ue_j=e_{j+1}$, an arbitrary sequence $f$, $r\ge1$ and $l\in\Z$ put
\[
 H^l=u_r(J(y))U^l f,\qquad G^l=u_{r-1}(J(y))U^l f .
\]
Writing $b_j=b_j(y)$, one has for every $j$
\begin{equation}\label{eq:scattering}
 b_{j-r}\col{H^{l+1}_j\\ G^{l+1}_{j-1}}
   =\begin{pmatrix} b_j&-s_r\\s_r&-b_j\end{pmatrix}
     \col{H^l_{j-1}\\G^l_j}.
\end{equation}
The reverse identity interchanges the columns and replaces $b_{j-r}$
by $b_{j+r}$, leaving the matrix unchanged.
\end{lemma}
\begin{proof}
The only addition law needed is
\begin{equation}\label{eq:add}
 b_{j-n}b_{j+n}=b_j^2-s_n^2,
\end{equation}
which follows from the sine product formula even for complex $y$.
Let $X_n=u_n(J(y))U^l f$, $Y_n=u_n(J(y))U^{l+1} f$ and
$X_{-1}=Y_{-1}=0$. We show simultaneously
\begin{align}
 b_{j-n}Y_n(j)&=b_jX_n(j-1)-s_n X_{n-1}(j),\label{eq:ind1}\\
 b_{j+n}X_n(j-1)&=b_jY_n(j)-s_n Y_{n-1}(j-1).\label{eq:ind2}
\end{align}
The case $n=0$ follows by shifting. Having both equations at $n$, put
$m=n+1$. Apply \eqref{eq:ind1} at $j-1$ and \eqref{eq:ind2} at $j+1$
in the three-term recurrences. This gives
\begin{align}
 s_m X_m(j-1)&=b_j X_n(j)+b_{j-m}Y_n(j-1),\label{eq:rise1}\\
 s_m Y_m(j)&=b_j Y_n(j-1)+b_{j+m}X_n(j).\label{eq:rise2}
\end{align}
Multiply \eqref{eq:rise1} by $b_j$ and subtract $b_{j-m}$ times
\eqref{eq:rise2}. The result on the right is $s_m^2 X_n(j)$ by
\eqref{eq:add}. Divide by $s_m\ne0$. This gives \eqref{eq:ind1} at
$m$. Exchanging the equations and using $b_{j+m}$ gives \eqref{eq:ind2}.
The two identities of the lemma are the two rows from
\eqref{eq:ind1}, \eqref{eq:rise1} and the two from
\eqref{eq:ind2}, \eqref{eq:rise2}, respectively. In particular the
identities hold at zeros of the factors on the left.
\end{proof}

\subsection{Sine products}
For $0\le k\le n$ write $C_{n,k}=d_n/(d_k d_{n-k})$.
We recall the expansion from \cite[(6.12), (6.31)]{LY}, with our phase convention.
\begin{lemma}\label{lem:binomial}
For all $n\ge0$ and $j\in\Z$,
\begin{align}
 u_n(J(y))e_j
 &=\sum_{k=0}^n
 \frac{\prod_{h=1-k}^{n-k} b_{j+h}(y)}{d_k d_{n-k}}\,e_{j+n-2k},
 \label{eq:binomial}\\
 \prod_{h=1}^n b_h(y)
 &=\ii^{-n}\sum_{k=0}^n(-1)^k C_{n,k}
       \exp\big(\ii(n-2k)(y+(n+1)\theta/2)\big).
 \label{eq:product}
\end{align}
\end{lemma}
\begin{proof}
For \eqref{eq:binomial}, use \eqref{eq:rise1} at degree $m=n$ with
initial vector $e_j$. In row $i=j+n-2k$ it expresses the new coefficient,
multiplied by $s_n$, as the sum of $b_{i+1}$ times the previous coefficient
with index $k-1$ from $e_j$ and $b_{i+1-n}$ times the previous one with
index $k$ from $e_{j+1}$. Factoring out
$\prod_{h=2-k}^{n-k} b_{j+h}/(d_kd_{n-k})$ leaves
\[
 b_{j+n+1-2k}s_k+b_{j+1-2k}s_{n-k}=s_n b_{j+1-k}.
\]
This is the sine addition formula, also valid at $k=0,n$ with the
missing term zero. Induction starts at the identity matrix.
For \eqref{eq:product}, expand the product of exponentials or use
\[
 \prod_{h=1}^n (1-X\e^{\ii(2h-1-n)\theta})
       =\sum_{k=0}^n(-1)^k C_{n,k}X^k .
\]
The latter follows on adding the last factor and shifting the others by
$-\theta$, using
$\e^{-\ii k\theta}s_{n-k}+\e^{\ii(n-k)\theta}s_k=s_n$.
\end{proof}

\subsection{An inverse from a conserved quantity}
We give a proof of the finite inverse used below, related to
\cite[Lemma 6.5]{QW}. Its role is to control a forward solution without
placing a lower bound on every edge on the backward half of its window.

On the window $\win l\cap\Z$ use the $2l$-by-$2l$ matrix $T_l(y)$
with successive groups of columns
\begin{equation}\label{eq:T}
 u_i(J(y))e_0,\qquad u_i(J(y))e_{-1},\qquad 0\le i<l.
\end{equation}
All these columns are supported in the window. For any solution $\psi$
of the equation at the interior sites $-l+1,\ldots,l-2$ one has
\begin{equation}\label{eq:analysis}
 T_l(y)^t\psi|_{\win l}
    =\col{\psi_0 u^{[l]}(E)\\ \psi_{-1}u^{[l]}(E)} .
\end{equation}
Indeed a polynomial of degree at most $l-1$, evaluated at site $0$ or $-1$,
uses the eigenvalue equation only at those interior sites.

\begin{lemma}\label{lem:kernel}
Define a skew matrix, first entry by entry at a generic angle, by
\[
 K_{ij}(y)=
 \begin{cases}
 (-1)^{(i-j-1)/2}\, b_0(y)/b_{(i+j+1)/2}(y),& i-j\text{ odd},\\
 0,&i-j\text{ even}.
 \end{cases}
\]
If $b_j(y)\ne0$ for $1\le |j|<l$, then, with $K_l$ its compression
and $\mathcal J=\left(\begin{smallmatrix}0&I_l\\-I_l&0\end{smallmatrix}\right)$,
\begin{equation}\label{eq:inverse}
 T_l^t K_l T_l=\mathcal J,\qquad T_l^{-t}=K_l T_l\mathcal J^{-1}.
\end{equation}
We take $b_0/b_0=1$.
\end{lemma}
\begin{proof}
Formally $J(y)K=KJ(y)$, involving only finite sums in each entry. When
$i-j$ is odd both sides vanish. For $i-j=2m$ put $a=(i+j)/2$.
The required equality is
$(b_{i+1}+b_{j+1})/b_{a+1}=(b_i+b_j)/b_a$, both equal to
$2\cos(m\theta)$. For a polynomial $p$ write $D(y)=p(J(y))K(y)$.
Both $D$ and $J(y)D$ are skew. Vanishing of the $aa$ entry of the latter
gives $b_a D_{a,a-1}=b_{a+1}D_{a+1,a}$. By translating the kernel one has
\[
 b_a(y)D(y)_{a,a-1}=b_0(y)D(y+a\theta)_{0,-1}.
\]
Thus $D(y)_{0,-1}$ is invariant under irrational rotation. It is a
meromorphic function of $y$, periodic on the real line, and is constant
on a dense real orbit avoiding all singularities. Hence it is constant.
As $y\to0$, $K(y)e_{-1}$ tends coordinatewise to $e_0$. The constant is
$\int p\,\dd\mu$. For $p=u_i u_j$ this gives $\delta_{ij}$.
Move the polynomials through $K$ in the bilinear form on the columns
in \eqref{eq:T}. The equal-center entries vanish by skewness, and the
other two blocks are $I_l,-I_l$. This gives \eqref{eq:inverse}.
No bound on the full matrix $K$ is used. Analytic continuation of the
finite identity only requires nonvanishing of the displayed finite
list of edges, since for opposite parities the index $(i+j+1)/2$
has absolute value at most $l-1$.
\end{proof}

\subsection{Small angles and a second solution}

Let $R_l=\sum_{h=1}^{l-1}|s_h|^{-1}$. The solution $v$ of the
second kind is determined by $v_0=0$, $v_1=1/s_1$ and the recurrence
at $j\ge1$. We never impose the homogeneous equation on $v$ at $0$.

\begin{lemma}\label{lem:small}
If $|y|\le1$ and $|y|R_l\le c$ for a sufficiently small absolute $c$,
then, also for complex $y$,
\begin{equation}\label{eq:small}
 \|T_l(y)-T_l(0)\|+\|T_l(y)^{-t}-T_l(0)\|\le C |y|R_l.
\end{equation}
In particular, for arbitrary fixed initial data, the local solution
is analytic in that disk and satisfies
\begin{equation}\label{eq:window}
 \|\psi|_{\win l}\|\asymp
       (|\psi_0|^2+|\psi_{-1}|^2)^{1/2}\sqrt{S_l(E)} .
\end{equation}
At $y=0$ one has
$\|v^{[l]}(E)\|\le C R_l\sqrt{S_l(E)}$.
\end{lemma}
\begin{proof}
The columns of $T_l(0)$ are $e_j$ and $(-1)^j e_{-1-j}$, $0\le j<l$.
Set $A_j(y)=\prod_{h=1}^j b_h(y)/s_h$. In column $j$ of the first
group, row $j-2k$ has coefficient
\begin{equation}\label{eq:Tentries}
 \begin{cases}
 A_j(y),&k=0,\\
 (-1)^{k-1} b_0(y) A_{k-1}(-y) A_{j-k}(y)/s_k,&1\le k\le j .
 \end{cases}
\end{equation}
This follows from \eqref{eq:binomial}. The second group is obtained by
reflection $i\mapsto-1-i$, changing $y$ to $-y$ and multiplying column
$j$ by $(-1)^j$. Since $|A_j(y)-1|\le \exp(C|y|R_l)-1$, sum the operator
norms of the partial diagonals indexed by $k$. The first bound follows,
and inversion by a Neumann series gives the second one. Equation
\eqref{eq:analysis} gives \eqref{eq:window}. All noncentral edges used
to solve the recurrence are nonzero. For the final assertion use data
$(\psi_0,\psi_{-1})=(0,1)$. The positive part, including site zero,
is $-b_0(y)$ times the second solution with edges $b_j(y)$.
Its norm is bounded by $C |y|R_l\sqrt{S_l}$ by \eqref{eq:small}.
Divide by $|b_0(y)|$ and let $y\to0$.
\end{proof}

\subsection{Two scalar identities}
For real $E,F$ and $l\ge1$, telescoping the recurrence gives
\begin{equation}\label{eq:cd}
 (E-F)\sum_{i=0}^{l-1}u_i(E)u_i(F)
  =s_l\big(u_l(E)u_{l-1}(F)-u_{l-1}(E)u_l(F)\big).
\end{equation}
The diagonal limit is
$S_l=s_l((\partial_E u_l)u_{l-1}-u_l\partial_E u_{l-1})$.
The Wronskian identity
$s_{i+1}(v_{i+1}u_i-u_{i+1}v_i)=1$ also gives
\begin{equation}\label{eq:vol}
 u_j(F)-u_j(E)=(F-E)\sum_{0\le i<j}
       (v_j(E)u_i(E)-u_j(E)v_i(E))u_i(F).
\end{equation}
Indeed the right side has zero initial value and the same inhomogeneous
recurrence as the difference. The triangular kernel on $[0,l)$ has
Hilbert--Schmidt norm at most $2\|v^{[l]}(E)\|\sqrt{S_l(E)}$ by the
triangle inequality. Consequently, with
$a=2|E-F|\|v^{[l]}(E)\|\sqrt{S_l(E)}<1$,
\begin{equation}\label{eq:local-mass}
 \|u^{[l]}(F)-u^{[l]}(E)\|\le \frac{a}{1-a}\sqrt{S_l(E)} .
\end{equation}

%% file: 03-frostman.tex
\section{Solution growth on a Frostman set}\label{sec:frostman}

Here and below, bounds on the norm of a polynomial of $J(y)$ give
uniform bounds for that polynomial on $K_\alpha$ by the spectral theorem.
The following estimates include a denominator even when its successor
is arbitrarily large.

\begin{lemma}\label{lem:rough}
For a convergent $p/q$ with successor denominator $Q$, put
$\Delta=q\theta-\pi p$ and
$G_n(x)=\prod_{h=1}^n 2\sin(x+h\theta)$. Then
\begin{align}
 R_q &\le C q\log(2q),&
 \left|\log\frac{|d_{q-1}|}{q}\right|
      &\le C(q/Q)\log(2q),\label{eq:rq}\\
 \mathcal C_q:=\sum_{k=1}^{q-1}|C_{q,k}|
   &\le C(q/Q)\log(2q)\exp(C(q/Q)\log(2q)),&
 \|G_q\|_\infty&\le 2+\mathcal C_q .\label{eq:cq}
\end{align}
In particular, for an absolute $C_0$ and $q\ge3$,
\begin{equation}\label{eq:almostend}
 \|u_{q-1}(J)\|+\|u_{q-2}(J)\|+\|P_q(J)\|\le q^{C_0}.
\end{equation}
\end{lemma}
\begin{proof}
The points $j\alpha$, $0\le j<q$, modulo one are separated by $1/(2q)$.
The inverse sine sum follows by ordering their distances to zero.
The same estimate holds on the rational grid. Since
$|\Delta|\le\pi/Q$, the change of each sine factor in replacing
$\theta$ by $\pi p/q$ is at most $2\pi/Q$. In estimating a ratio and
its inverse use $1+t\le\e^t$ with the inverse sine sum on the appropriate
grid. The rational product through $q-1$ has absolute value $q$, by
factoring $(z^q-1)/(z-1)$ at $1$. This proves \eqref{eq:rq}.
For $1\le k<q$,
\begin{equation}\label{eq:ck}
 |C_{q,k}|=\frac{|s_q|}{|s_k|}
       \prod_{h=1}^{k-1}\frac{|s_{q-h}|}{|s_h|},\qquad
 \frac1{|d_k d_{q-1-k}|}=\frac1{|d_{q-1}|}
       \prod_{h=1}^{k}\frac{|s_{q-h}|}{|s_h|}.
\end{equation}
The second formula includes $k=0$. Use $|s_{q-h}|\le |s_h|+2|\Delta|$
and \eqref{eq:product} to obtain \eqref{eq:cq}.
By \eqref{eq:binomial}, $\|P_q(J(y))\|\le(2+\mathcal C_q)^2$ for real $y$,
by summing the norms of the shifted diagonals. Also
\begin{equation}\label{eq:remove-last}
 |G_{q-1}(x)|\le C\|G_q\|_\infty
       \min\{q,|\sin(x+q\theta)|^{-1}\}.
\end{equation}
The first bound follows by subtracting the value at the nearest
zero of the last factor and using Bernstein's inequality for a
trigonometric polynomial of degree $q$. The second follows by division.
Thus \eqref{eq:ck} and \eqref{eq:binomial} give the polynomial bound
on $u_{q-1}$. Finally
$s_{q-1}u_{q-2}=E u_{q-1}-P_q/d_{q-1}$ and
$|s_{q-1}|^{-1}\le C q$. This proves \eqref{eq:almostend}.
\end{proof}

\begin{lemma}\label{lem:good}
Suppose $\sigma$ is an $s$-Frostman probability on $K_\alpha$, $s>0$.
For some $\beta>0$ and $C<\infty$, at $\sigma$-almost every energy
\begin{equation}\label{eq:good-basic}
 S_l(E)\ge l^\beta \quad(l\text{ large}),\qquad
 S_{q-1}(E)\le q^C\quad(q\text{ a large denominator}).
\end{equation}
For finite type, there is a compact set $\mathcal G$ of positive
$\sigma$-measure on which, for every integer $l\ge1$,
\begin{equation}\label{eq:good}
 C_*^{-1}l^\beta\le S_l(E)\le C_* l^{C_*}.
\end{equation}
\end{lemma}
\begin{proof}
The minimum of $\int |p|^2\,\dd\mu$ over polynomials of degree less than
$l$ and with $p(E)=1$ is $1/S_l(E)$, by Cauchy--Schwarz in the orthonormal
basis. Test with
$p(F)=(1-(F-E)^2/64)^{\lfloor(l-1)/2\rfloor}$. On $[-4,4]$ this gives
\[
 S_l(E)^{-1}\le\mu(B(E,l^{-1/4}))+C\e^{-c\sqrt l}.
\]
Integration against $\sigma$ bounds the mean by $C l^{-s/4}$. The first
part of \eqref{eq:good-basic} follows by Markov's inequality and
Borel--Cantelli along the powers of two, followed by monotonicity.
One may use any $\beta<s/4$ by first taking a slightly larger exponent.

For either polynomial $f=u_{q-1},u_{q-2}$, the set $|\partial_E f|>q^B$
has at most $2q+1$ components. On any one of them the subset
$|f|\le q^{C_0}$ has diameter at most $2q^{C_0-B}$ by monotonicity.
By \eqref{eq:almostend}, this covers the exceptional energies in the
spectrum. Choose $B>C_0+3/s$ and sum the Frostman bounds over
denominators. Borel--Cantelli and the diagonal limit in \eqref{eq:cd}
give the second assertion of \eqref{eq:good-basic}. For finite type,
interpolate between successive $q-1$ using $Q\le C_\alpha q^\tau$.
Restricting to uniform thresholds and then to a compact set gives
\eqref{eq:good}, including the initial finite range after changing
$C_*$.
\end{proof}

\begin{prop}\label{prop:liouville}
If $\limsup_i\log q_{i+1}/\log q_i=\infty$, then $D(\alpha)=0$.
\end{prop}
\begin{proof}
If $D(\alpha)>0$, take a Frostman probability of some positive order
$s$. Choose a set $\mathcal G$ of positive mass on which the second
bound of \eqref{eq:good-basic} holds uniformly. Along denominators with
$\log Q/\log q\to\infty$ take $m=\lceil A\log Q\rceil$ where $A$ is a
large fixed constant. Then $(m+1)q<Q-1$. Let $D_q$ denote the compression
of $J$ to $[0,q)$. For $0\le h<m$, its compression to $[hq,(h+1)q)$
is, up to an alternating change of signs, within $C m/Q$ of $D_q$
in operator norm. Both connecting edges have size at most $C m/Q$.
These facts follow by replacing $hq\theta$ by $h\pi p+h\Delta$.

If $\dist(E,\spec D_q)>C' m/Q$ with $C'$ large enough, solve the
equation on each block by its inverse. For the block norms
$X_h=\|u|_{[hq,(h+1)q)}\|$ this gives
\[
 8X_h\le X_{h-1}+X_{h+1},\qquad 0\le h<m,\quad X_{-1}=0 .
\]
Since $X_0\ge1$, induction gives $X_m\ge7^m$. This contradicts
$S_{Q-1}\le Q^C$ for $A$ large. Thus $\mathcal G$ is covered by $q$
intervals of radius $C'm/Q$, of total $\sigma$-mass at most
$C''q(m/Q)^s\to0$, a contradiction.
\end{proof}

From this point through the comparison of dimensions we work at finite
type, choosing a compact set as in \eqref{eq:good} on just one of the
two spectra. We call that side the source. In estimates concerning a
single frequency the notation will refer to that frequency.

%% file: 04-scattering.tex
\section{Fourier modulation at a near return}\label{sec:scat}

Here $Q$ denotes any sufficiently large convergent denominator on the source
side. An integer $r$ under consideration satisfies
\begin{equation}\label{eq:return}
 1\le r<Q,\quad r\alpha=P+\delta,\quad |\delta|\le Q^{-1+\eta},
 \qquad \varepsilon=(-1)^P ,
\end{equation}
where $0<\eta<1/4$ will be made small. Put
$A=u_r(J)$, $B=u_{r-1}(J)$, $a=u_r(E)$, $b=u_{r-1}(E)$ and
$D_E=(a^2+b^2)^{1/2}$. This last number is positive by the recurrence.
Let $\mathcal M e_j=\e^{\ii j\theta}e_j$. For an operator $T$ with
domain $\ell^2(\Z)$ we measure its size on approximate eigenvectors by
\begin{equation}\label{eq:seminorm}
 \np{T}=\lim_{\epsilon\downarrow0}
 \sup\{\|TF\|:\|F\|=1,\ \|(J-E)F\|\le\epsilon\}.
\end{equation}
All limits in this definition are taken at fixed frequency, energy,
degree and modulation index. In particular, for a polynomial $p$,
$\np{p(J)-p(E)I}=0$.

\begin{prop}\label{prop:scat}
There exist $\eta>0$, $e>0$, $\sigma_0>0$ and $0<\rho<1$,
uniform for $E\in\mathcal G$, such that for \eqref{eq:return} and
$|l|\le Q^e$ one has
\begin{equation}\label{eq:low}
 \np{A\mathcal M^l-\varepsilon^l a\mathcal M^l}
   +\np{B\mathcal M^l-(\varepsilon\e^{-\ii\theta})^l b\mathcal M^{-l}}
       \le C Q^{-\sigma_0} D_E.
\end{equation}
For every fixed $c>0$ and sufficiently large $Q$,
\begin{equation}\label{eq:high}
 \sum_{|l|>Q^e}\e^{-c|l|^\rho}
  \big(\np{A\mathcal M^l}+\np{B\mathcal M^l}\big)\le Q^{-10}D_E.
\end{equation}
After choosing the exponents, one can decrease $\eta$ without changing
$\sigma_0$.
\end{prop}

The proof first controls initial values on small Fourier arcs. A path
count then suffices except extremely close to a zero denominator.
There the two-channel formulas admit holomorphic continuation on
the appropriate local solution space. The restriction $r<Q$ leaves
room for the local solutions and enters a separate estimate on the
large modulation tail.

\subsection{Fourier coordinates and local solutions}
Use $\widehat F(\xi)=\sum_j F_j\e^{-\ii j\xi}$ with normalized measure
on $\R/2\pi\Z$. Direct computation gives
\[
 \widehat{JF}(\xi)=
 -2\ii\e^{\ii\theta/2}\cos(\xi-\theta/2)\widehat F(\xi-\theta)
 +2\ii\e^{-\ii\theta/2}\cos(\xi+\theta/2)\widehat F(\xi+\theta).
\]
For $h\in\{0,1\}$ set
\[
 \xi_j=\pi/2+\theta/2+h\pi+j\theta+y,\quad
 c_h=(-1)^h\ii\e^{\ii\theta/2},\qquad f_j=c_h^{-j}\widehat F(\xi_j).
\]
In these coordinates $J$ acts as $J(y)$, and $\mathcal M$ acts
as $c_h^{-1}U$. These are identities on any finite set of positions
for almost every real $y$. They follow first for trigonometric polynomials
and then by continuity in $L^2$. In particular the notation of
Lemma~\ref{lem:edge} gives
\begin{equation}\label{eq:orbit}
 \widehat{A\mathcal M^l F}(\xi_j)=c_h^{j-l} H^l_j,\qquad
 \widehat{B\mathcal M^l F}(\xi_j)=c_h^{j-l} G^l_j .
\end{equation}

Take $b_* =1/(8\tau)$ and $L=\lfloor Q^{b_*}\rfloor$. For each
$0<\eta<1/4$ in \eqref{eq:return} we have
\begin{equation}\label{eq:margin}
 \min(r,Q-r)\ge c_\alpha Q^{(1-\eta)/\tau},\qquad
 \sum_{j=1}^{L}|s_j|^{-1}\le C_\alpha L^\tau\log(2L).
\end{equation}
The first inequality follows from \eqref{eq:type} at $r$ and $Q-r$,
using $\dn{Q\alpha}<1/Q$. For the second, order a separated set on the circle.
Choose an absolute $c_0>0$ small enough that
\[
 d_Q=\frac{c_0}{Q\log(2Q)}
\]
satisfies Lemma~\ref{lem:small} at length $Q$ even for $|y|\le 2d_Q$.
Let $\psi(y)$ have fixed initial values $\psi_0,\psi_{-1}$, and solve
the equation at energy $E$ on the interior of $\win Q$. Write
$M_\psi=(|\psi_0|^2+|\psi_{-1}|^2)^{1/2}\sqrt{S_Q(E)}$.

\begin{lemma}\label{lem:cut-arcs}
There are $e_0,c_1,c_2>0$ independent of $\eta\in(0,1/4)$ with the
following properties.
\begin{enumerate}
\item For $|y|\le d_Q$ complex, $\|\psi(y)|_{\win Q}\|\asymp M_\psi$.
For $p=r,-r$ and $d\le10 Q^{e_0}$,
\begin{equation}\label{eq:small-local}
 \|\psi(y)|_{[p-d,p+d)}\|\le C Q^{-c_1}M_\psi.
\end{equation}
\item Let $\mathcal Z_Q$ be the union of arcs of radius $10Q^{-1/3}$
about $\pi/2+\theta/2+h\pi+j\theta$ for $h=0,1$ and
$|j|\le Q^{e_0}$. Then
$\np{\one_{\mathcal Z_Q}\cF}\le C Q^{-c_2}$, where $\cF$ is Fourier transform.
\end{enumerate}
\end{lemma}
\begin{proof}
For the first assertion use \eqref{eq:window} at length $Q$.
At center $p$ the local angle, after subtracting an integer multiple
of $\pi$, is $O(Q^{-1+\eta})$. Subtracting $\pi$ amounts to a
diagonal change of signs. By \eqref{eq:margin}, the window of radius
$L$ is inside the original one and Lemma~\ref{lem:small} applies there.
It applies also at radius $d\le L$. The ratio of the two norms is
bounded by $C\sqrt{S_d(E)/S_L(E)}$. By \eqref{eq:good} this is bounded by
$C d^{C_*/2}Q^{-b_*\beta/2}$. Take $e_0$ sufficiently small.

For the second assertion use the same ratio at the central cut with
radii $\lceil 2Q^{e_0}\rceil$ and $L$. The angles now satisfy
$|y|\le10Q^{-1/3}$, still within the range of
Lemma~\ref{lem:small} at $L$. The arcs translated by $j\theta+h\pi$ for
$-L\le j<L$ are disjoint by \eqref{eq:type}. On this real interval of
$y$, replace the actual finite column $f$ by the exact solution with
its two initial values. The difference has $L^2$ norm tending to zero
as $\|(J-E)F\|\to0$. Indeed at fixed $Q$ all noncentral edges used
by the finite recurrence are bounded away from zero, so the error is
bounded by a finite constant times the $L^2$ norm of finitely many
translates of the Fourier residual. The constant may depend on $Q$.
Integrate the squared ratio estimate, using disjointness and
$\|F\|=1$ for the long window, then take the residual limit.
\end{proof}

\subsection{Path estimates away from the poles}

Use \eqref{eq:scattering} repeatedly for $l>0$ and its reverse for $l<0$.
Write $\varsigma=\sgn(l)$, omitting the trivial case $l=0$.
The denominator for the edge with label $j$ is $b_{j-\varsigma r}$.
Its zeros as a function of the angle of that edge are simple.
After division, compare each step with the diagonal matrix
$\operatorname{diag}(\varepsilon,-\varepsilon)$, in the same direction.
At distance $d$ to the nearest zero, on the real axis or with
$|\Im y|\le1$, the entrywise error is at most
\begin{equation}\label{eq:pert}
 C Q^{-1+\eta}/d.
\end{equation}
Here $d$ is complex Euclidean distance modulo $\pi$ in the $y$ variable.
This follows from $r\theta=P\pi+\pi\delta$ and the elementary sine bounds.
Starting the diagonal propagation at $(a f_j,b f_j)$ gives
$\varepsilon^l a f_{j-l}$ and $(-\varepsilon)^l b f_{j+l}$.
Since $c_h^2=-\e^{\ii\theta}$, formula \eqref{eq:orbit} gives exactly the
two main terms of \eqref{eq:low}.

Take $m_0=\lfloor Q^e\rfloor$, with
$4e<\min(e_0,b_*,1/6)$, and decrease $e,\eta$ further below as needed.
In a segment of $m_0$ consecutive steps traced back from a single output,
the accessible edge labels lie within $m_0+1$ of that output.
By \eqref{eq:type} at most one edge label can have distance less than
$Q^{-1/3}$ from a pole. On all other edges the error is at most
$b_0^*=C Q^{-2/3+\eta}$. If all distances are at least $d_Q/2$,
the exceptional edge has coefficients of modulus at most
$B_0^*=C Q^\eta\log(2Q)$, chosen at least $2$.

We record the count which prevents repeated multiplication by this large
bound. For positive propagation the two inputs at edge $j$ are
$H_{j-1}$ and $G_j$. When tracing back one step further these come from
edges $j-1$ and $j+1$, respectively. Keeping the channel keeps the
direction of travel on edge labels. Changing the channel reverses it.
The negative propagation interchanges the directions. Two visits to
one edge therefore require an intervening channel change at a different edge.
With $k$ changes on ordinary edges one visits the exceptional edge
at most $k+1$ times. Choose the positions of the $k$ changes, then
allow a binary choice at each exceptional visit. The sum of moduli
of all path weights leading to the output is at most
\[
 (1+b_0^*)^{m_0}\sum_{k=0}^{m_0}\binom{m_0}k
      (b_0^*)^k (2B_0^*)^{k+1}\le C B_0^*,
\]
since $m_0 b_0^* B_0^*=o(1)$ for small $e,\eta$.
If no edge is exceptional, the absolute row sum of the difference
from diagonal propagation is at most $C m_0 b_0^*$ by telescoping.
By concatenating short segments, the absolute path sum for $|l|$ steps
when all distances are at least $d_Q/2$ is bounded by
\begin{equation}\label{eq:path}
 (C B_0^*)^{1+|l|/m_0}.
\end{equation}

Fix $r,Q,l$ and take unit approximate eigenvectors. On the real set of
output angles for which every accessible distance is at least $d_Q/2$,
replace $H^0,G^0$ by $a f,b f$. The error tends to zero in $L^2$ since
$\np{A-aI}=\np{B-bI}=0$ and the path bound is finite for the fixed
parameters. To pass from a uniform absolute row bound to an $L^2$ bound
we may pay $C(1+|l|)$, by grouping paths by initial channel and translate,
then applying the triangle inequality.
For $|l|\le m_0$ the error from diagonal propagation on the set without
an exceptional edge is therefore at most $C m_0^2 b_0^*D_E$ in the
residual limit. On the remaining safe set some edge is within $Q^{-1/3}$
of a pole. Since $r\theta$ is within $\pi Q^{-1+\eta}$ of $\pi\Z$,
every possible input angle is then in $\mathcal Z_Q$. Indeed its edge
offset has absolute value at most $2m_0+3$. The second assertion of
Lemma~\ref{lem:cut-arcs} bounds the error there by
$C m_0 B_0^* Q^{-c_2}D_E$.

\subsection{Continuation through a pole}\label{sub:pole}
For now assume $1\le |l|\le(Q-r)/10$. Consider the remaining real
angles, where some accessible edge comes within $d_Q/2$ of a pole.
Distinct possible offsets differ by at most $2|l|+2<Q$. Their pole
centers modulo $\pi$ are separated by at least $\pi/(2Q)$ by
\eqref{eq:best}. Thus we can work on one arc at a time.
Write the angles on it as $\xi_j$ above, with $|y|\le d_Q/2$ and
the pole edge labeled $\varsigma r$. The input and output indices all
satisfy $|j-\varsigma r|\le2|l|+3$, so lie strictly inside $\win Q$,
by \eqref{eq:margin}.

First treat the two initial data $\psi_0,\psi_{-1}$ as arbitrary
constants, independent of $y$. Solve on $\win Q$ as in
Lemma~\ref{lem:cut-arcs}. In the path expansion use the analytic initial
values $a\psi_j(y)$ and $b\psi_j(y)$. The resulting output is meromorphic
on $|y|\le d_Q$, with only one possible singularity, at $0$.

\emph{This singularity is removable.} On a possibly much smaller disk
about $0$, continue the same solution out to the two sites
$\pm(3Q+5)$. Only a finite list of edges with nonzero indices must be
divided by, all nonvanishing at $0$. The edge $b_0$ is never divided
by in constructing this solution. In the smaller disk the initial
values used in the path expansion are exactly the corresponding
entries of $u_r(J(y))\psi(y)$ and $u_{r-1}(J(y))\psi(y)$ by the
interior eigenvalue equation. On its punctured part, repeated use of
\eqref{eq:scattering} gives the output as the corresponding entries
of $u_r(J(y))U^l\psi(y)$ and $u_{r-1}(J(y))U^l\psi(y)$.
All shifts needed for these expressions are contained in the extended
window. They are holomorphic at zero, being finite sums of holomorphic
quantities. This proves removability. In particular no bound on the
extended solution on the original circle of radius $d_Q$ is required.

On $|y|=d_Q$ all distances are at least $d_Q$, by the separation just
proved. Estimate \eqref{eq:path} and the long window bound of
Lemma~\ref{lem:cut-arcs} give the pointwise output bound
\[
 (C B_0^*)^{1+|l|/m_0} D_E M_\psi .
\]
For $|l|\le m_0$ the short window estimate \eqref{eq:small-local}
instead gives $C B_0^* Q^{-c_1}D_E M_\psi$, including the diagonal
comparison term. Indeed all required indices are within $2m_0+3$ of
$\varsigma r$. By the maximum modulus principle the same bounds hold
inside the disk. They are uniform for the two arbitrary initial data.

We justify the use of these bounds on an approximate eigenvector.
On the real arc take initial data $f_0,f_{-1}$, now depending measurably
on $y$. Uniformity for all constant initial data permits this pointwise
substitution. By \eqref{eq:window}, the $L^2$ norm of $M_\psi$ over the
arc has bounded limsup as the spectral residual tends to zero. Indeed
the actual column on $\win Q$ differs from the exact one by a term
tending to zero in $L^2$ for fixed $Q$, by solving the inhomogeneous
finite recurrences. The translated arcs have bounded overlap, since
each group of $Q$ consecutive indices gives disjoint arcs.

On a closed real subinterval around zero strictly inside the smaller
disk, the same finite-recurrence argument applies to the extended
window. Acting on it by the indicated fixed polynomials and shifts
therefore gives the required outputs with $L^2$ error tending to zero.
On the rest of the real arc the path coefficients have no poles and
are bounded for the fixed parameters. There one first replaces
$H^0,G^0$ by $af,bf$ in $L^2$, then replaces the initial finite column
by the exact solution on $\win Q$. This covers the entire arc.
There are at most $C(1+|l|)$ such arcs. The triangle inequality for the
short paths gives a total error at most
$C m_0 B_0^* Q^{-c_1}D_E$ there, in the residual limit.

Choose $e,\eta>0$ so small that also
$e+2\eta<\min(c_1,c_2)/2$. The margins in \eqref{eq:margin} ensure
$m_0\le(Q-r)/10$ for large $Q$. Combining the real and complex
estimates proves \eqref{eq:low} with a positive $\sigma_0$.

\subsection{The tail and a complementary product}
For $m_0<|l|\le(Q-r)/10$ the same argument gives
\[
 \np{A\mathcal M^l}+\np{B\mathcal M^l}
       \le C(1+|l|)(C B_0^*)^{1+|l|/m_0}D_E.
\]
For $1-\rho<e/2$, $(1+|l|/m_0)\log Q=o(|l|^\rho)$ uniformly in
this range. Thus the weighted sum is smaller than every fixed
negative power of $Q$ times $D_E$ for $Q$ sufficiently large.

For larger $|l|$ write $D=Q-r$. We will use
\begin{equation}\label{eq:complement}
 \log(1+\|A\|+\|B\|)\le C_\alpha(1+D)^{1-\xi}\log(2Q),
 \qquad \xi=1/(2\tau).
\end{equation}
Here is a proof. For a rotation segment of length $1\le m\le Q$
the difference between the count in an interval and $m$ times its
length is at most $C_\alpha m^{1-\xi}$, uniformly in the starting
point. A full denominator block of length $q$ has error $O(1)$, since
it differs pointwise from a shifted uniform grid by at most $1/q$.
Use blocks of length the last denominator at most $\sqrt m$.
By \eqref{eq:type} this length is at least $c_\alpha m^{1/(2\tau)}$,
and the remaining segment has length at most $\sqrt m$.
For $m=Q$ use the full block bound directly.

Apply these bounds by integration against the variation of
\[
 f_Q(t)=\max\{\log|2\sin(\pi t)|,-4\log(2Q)\}.
\]
Its variation is $O(\log(2Q))$ and its mean is $O(Q^{-4})$ by the
zero mean of the untruncated logarithm and integration near its two
endpoint singularities. For $n=r$ or $r-1$, a sum of $n$ consecutive
terms equals a sum over $Q$ terms minus one of length $Q-n$.
This gives $\log\|G_n\|_\infty\le C_\alpha(1+D)^{1-\xi}\log(2Q)$.
For the denominator in \eqref{eq:binomial} use
\[
 \frac1{|d_kd_{n-k}|}=\frac1{|d_{Q-1}|}
    \prod_{j=1}^k\frac{|s_{Q-j}|}{|s_j|}
    \prod_{j=k+1}^{Q-1-n+k}|s_{Q-j}|.
\]
The first two factors together are at most a fixed power of $Q$ by
\eqref{eq:rq} and the proof of \eqref{eq:ck}. The last product has
length at most $D$ and satisfies the same logarithmic upper bound
using $f_Q$. Summing over the shifted diagonals proves
\eqref{eq:complement}.

Finally $D_E\ge cQ^{-C}$ by the Wronskian at $r$, since
$\|v^{[Q]}\|\le C Q\log(2Q)\sqrt{S_Q(E)}$ and \eqref{eq:good} holds.
By \eqref{eq:margin}, $D$ is at least a fixed positive power of $Q$
up to a constant. Taking also $1-\rho<\xi/2$ makes the logarithm of
$(1+\|A\|+\|B\|)/D_E$ equal to $o(D^\rho)$. This bounds the weighted
sum for $|l|>D/10$ and proves \eqref{eq:high}. This completes the
proof of Proposition~\ref{prop:scat}.

%% file: 05-pairing.tex
\section{Changing frequency and matching all near returns}\label{sec:pair}

The following assertion is the comparison used in the dimension argument.
Each direction starts with a good set on just its own side.

\begin{prop}\label{prop:pair}
Let $\alpha,\alpha'$ be as in \eqref{eq:modular}, of finite type.
Choose a compact good set $\mathcal G$ as in \eqref{eq:good} for one
of the two models. There exist $c,\eta>0$ and a compact relation of
triples $(E,E',\epsilon_*)\in K_\alpha\times K_{\alpha'}\times\{-1,1\}$
projecting onto $\mathcal G$ on that side, with the following property.
For every sufficiently large denominator $Q$ of $\alpha$ and every
$r$ satisfying \eqref{eq:return} let $r'=r+P$. Then
\begin{equation}\label{eq:pair}
 \left\|B'_{r'}(E')-g(P)
     \begin{pmatrix}1&0\\0&\epsilon_*\end{pmatrix} B_r(E)\right\|
 \le C Q^{-c}\|B_r(E)\|,\qquad
 g(N)=(-1)^{N(N-1)/2}.
\end{equation}
The sign $\epsilon_*$ is the same at all positions for the given triple.
One may equivalently use $\|B'_{r'}(E')\|$ on the right after increasing $C$.
\end{prop}

We give the exact kernel change before estimating its effect. In this
section the variables in sine products are measured in half-turns, so
$s(x)=2\sin(\pi x)$, $s_j=s(j\alpha)$. The parameters $P$ and $r$ in
\eqref{eq:return} are integers throughout.

\subsection{The double sine}
Use the following normalization of the classical double sine
(see also \cite{Kopp} for modular transformations of related products).
For $0<\Re z<1+\lambda$ define
\[
 \log C_\lambda(z)=\int_0^\infty
 \left(\frac{\sinh((1+\lambda-2z)t)}{2\sinh t\,\sinh(\lambda t)}
        -\frac{1+\lambda-2z}{2\lambda t}\right)\frac{\dd t}{t},
 \qquad D(x)=C_\lambda(1-x).
\]
The use of $D$ for this meromorphic function is confined to this section.
The integral is locally uniformly convergent, by cancellation at zero
and exponential decay of the hyperbolic ratio at infinity.
Thus $C_\lambda$ has no zeros in the strip and is positive on its
real interval. Reflection gives $C_\lambda(z)C_\lambda(1+\lambda-z)=1$.
Moreover,
\[
 C_\lambda(z+1)=s(z/\lambda)C_\lambda(z),\qquad
 C_\lambda(z+\lambda)=s(z)C_\lambda(z).
\]
For the first equation subtract the two integrals and change variable.
With $u=z/\lambda$ the difference is
\[
 \int_0^\infty\left(\frac1t-
       \frac{\cosh((1-2u)t)}{\sinh t}\right)\frac{\dd t}t .
\]
For $0<u<1$ the derivative is
$2\int_0^\infty\sinh((1-2u)t)/\sinh t\,\dd t=\pi\cot(\pi u)$
by the geometric series and the partial fractions of the cotangent.
The mean in $u$ is zero. To interchange integration use the uniform
Taylor remainder for $t\le1$ and integrate the two positive terms
separately for $t>1$. This proves the formula since $\log s(u)$ also
has zero mean on $(0,1)$. The other equation follows by the same
subtraction. These identities extend $C_\lambda$ meromorphically.

In particular $D$ is regular and nonzero for $-\lambda<\Re x<1$,
and
\begin{align}
 \frac{D(x-1)}{D(x)}&=s((x+\alpha)/\lambda),&
 \frac{D(x+\alpha)}{D(x)}&=\frac{s((x+\alpha)/\lambda)}{s(x+\alpha)},
       \label{eq:Dmove}\\
 D(x)D(-\alpha-x)&=1,&
 D(x)D(-x)&=\frac{s(x/\lambda)}{s(x)},\qquad D(0)^2=1/\lambda .
       \label{eq:Dref}
\end{align}
On $\Re x<1$ the function $D$ has no poles and vanishes at
$-\lambda-a\lambda-b$ for $a,b\in\Z_{\ge0}$. On $\Re x>-\lambda$
the reciprocal has no poles and vanishes at $1+a\lambda+b$.
These assertions follow by iterating the shifts into the strip.

For $k\ge0$ let $G_k^\alpha(x)=\prod_{j=1}^k s(x+j\alpha)$,
so $G_k^\alpha(0)=d_k$. For any integer $L$ such that $k+L\ge0$,
\begin{equation}\label{eq:Dprod}
 G_{k+L}^{\alpha'}(x/\lambda)
     =g(L)G_k^\alpha(x)\frac{D(x+k\alpha-L)}{D(x)} .
\end{equation}
Indeed start with $k=L=0$. Increasing $k$ by one on both sides adds
the factor $(-1)^L s((x+k\alpha-L+\alpha)/\lambda)$.
An increment of $L$ adds the same factor, by \eqref{eq:Dmove}
and $g(L+1)/g(L)=(-1)^L$. The identities are reversible as meromorphic
identities, covering negative $L$ as well.

\subsection{Matrix elements and integer labels}
For $l=0,1$ put
\[
 n=r-l,\quad n'=r+P-l,\quad d=n\alpha-P=\delta-l\alpha.
\]
The index $l$ in this section distinguishes the two polynomials.
Fourier harmonics below will be indexed by $h$.
Let $j,N$ be arbitrary integers and $j'=j+N$, $y=j\alpha-N$.
If $0\le k\le n$, $k'=k+L$ and $0\le k'\le n'$, set
\begin{align*}
 i&=j+n-2k, & M&=N+P-2L, & i'&=i+M=j'+n'-2k',\\
 v&=i\alpha-M,&
 \xi&=\frac{y-v+d}{2}=k\alpha-L=\lambda k-k',&
 Z&=\frac{y+v-d}{2}=y-\xi .
\end{align*}
For the matrix elements $A_{ij}^{(n)}=(u_n(J))_{ij}$ and
$A_{i'j'}^{\prime(n')}=(u'_{n'}(J'))_{i'j'}$ one has
\begin{align}
 A_{i'j'}^{\prime(n')}&=g(P)g(M)g(N)
          \mathcal D(y,v;d) A_{ij}^{(n)},\label{eq:Dkernel}\\
 \mathcal D(y,v;d)&=
 \frac{D(Z+d)}{D(Z)}\frac{D(0)^2}{D(\xi)D(d-\xi)} .
 \label{eq:Dweight}
\end{align}
Use \eqref{eq:binomial} and \eqref{eq:Dprod} on the numerator product
with argument $Z$, and on the two denominator products at zero.
The integer parts of the source and target numerator arguments are
both $N-L$ since $(j-k)\alpha=Z+N-L$ and
$(j'-k')\alpha'=Z/\lambda+N-L$. The sign is
\[
 (-1)^{P(N-L)}g(P)g(L)g(P-L)=(-1)^{PN+L}=g(P)g(M)g(N).
\]
All these equalities between matrix elements apply in the direction
where the relevant multiplier is regular. Zeros in the numerator
product are accounted for by evaluating its meromorphic identity at
a regular point of the ratio, or the inverse ratio for the reverse
identity. For legal $k,k'$ neither $D(\xi)$ nor $D(d-\xi)$ can have
a zero or pole, by irrationality of $\lambda$ and nonnegativity of
the corresponding source and target indices.

The two limiting multipliers take a simple form. From
\eqref{eq:Dmove}--\eqref{eq:Dref}, as meromorphic identities,
\begin{equation}\label{eq:Dlimit}
 \mathcal D(y,v;0)=\Phi((y-v)/2),\quad
 \mathcal D(y,v;-\alpha)=\Phi((y+v+\alpha)/2),\quad
 \Phi(t)=\frac{\sin(\pi t)}{\lambda\sin(\pi t/\lambda)},
 \quad\Phi(0)=1 .
\end{equation}
In particular $\Phi$ vanishes at every nonzero integer and
$1/\Phi$ vanishes at every nonzero integer multiple of $\lambda$.

\subsection{Observation in both directions}
Use the $\rho$ of Proposition~\ref{prop:scat}. We take smooth cutoffs
of Gevrey order $1/\rho$, meaning a bound $C^{m+1}(m!)^{1/\rho}$
on derivatives of order $m$. They can be formed from translates and
dilates of the function $\exp(-x^{-\rho/(1-\rho)})$ on $x>0$ extended
by zero elsewhere. Its derivative bounds follow by Cauchy's formula on
a disk of radius $c x$ and maximization of
$x^{-m}\exp(-c' x^{-\rho/(1-\rho)})$. The class is closed under finite
products and division by functions bounded away from zero, by the
Leibniz rule and induction with a larger geometric constant. In particular
we can use partitions of unity on compact subsets of open intervals.
Integration by parts optimized in $m$ bounds the Fourier coefficients
of a periodic function of this class by $C\exp(-c|h|^\rho)$.

Take $0\le\chi\le1$ even about $-\alpha/2$ in this class, equal to
one on $|y+\alpha/2|\le\lambda/2$ and zero for
$|y+\alpha/2|\ge\lambda/2+1/4$. For $m=0,1,2$ define
\begin{equation}\label{eq:obs}
 \chi_m(y)=(y+\alpha/2)^m\chi(y),\qquad
 V_m e_j=\sum_{N\in\Z}g(N)\chi_m(j\alpha-N)e_{j+N}.
\end{equation}
There are absolute positive constants $c,C$ such that
\begin{equation}\label{eq:frame}
 cI\le\sum_{m=0}^2V_m^*V_m\le CI,\qquad
 cI\le\sum_{m=0}^2V_m V_m^*\le CI .
\end{equation}
Indeed, at fixed $t=j+N$ the arguments $y=t\alpha-\lambda N$ have
spacing $\lambda$, and at fixed $j$ they have spacing $1$. Either
way there are at most three in the support, and at least one on
the plateau. In each of these groups the three rows of moments form
a Vandermonde matrix on nodes $y+\alpha/2$, each of modulus at most
$5/4$, with pairwise distances at least $1$. Its first as many rows
as there are nodes have determinant of modulus at least $1$, giving
a uniform bound for the inverse. Apply this to the quantities
$g(N)\chi(y)F_j$ at fixed $t$, or $g(N)\chi(y)F'_{j+N}$ at fixed $j$.
Summing in the fixed index gives \eqref{eq:frame}.

\subsection{Forward change of frequency}
We first suppose the good set is on the $\alpha$ side. We claim,
for each $m=0,1,2$ and $l=0,1$, that
\begin{equation}\label{eq:forward}
 \np{u'_{n'}(J')V_m-
        g(P)(-1)^{ml}u_n(E)V_m}
        \le C Q^{-c_1}D_E
\end{equation}
with some $c_1>0$, after decreasing $\eta$ if necessary.
In this proof we use an open region for the regularity of the
multiplier in \eqref{eq:Dkernel}. For fixed $y$ in the support and
$d$ near $-l\alpha$, the admissible $v$ satisfy
\begin{equation}\label{eq:chartplus}
 \xi>-\lambda,\qquad d-\xi>-\lambda,\qquad
 Z+d<1,\qquad Z>-\lambda .
\end{equation}
They form an interval of length strictly greater than $2\lambda$.
In fact the center of a closed interval of length $2\lambda$ inside it
may be chosen between
\[
 \max(y-\lambda-d,-\lambda+d-y)
 \quad\text{and}\quad
 \min(y+\lambda+d,2-\lambda-d-y).
\]
The four pairwise differences between upper and lower candidates are
$2(\lambda+d),2(1-y),2(\lambda+y),2(1-d)$ in some order.
They are bounded below by a positive constant since
$-\lambda+1/4\le y\le3/4$ and $|\delta|$ is small.

Split $\chi_m$ into a fixed finite sum of compactly supported Gevrey
pieces $\chi_*$ so that on each piece the same slightly longer interval
of $v$ works for all $d$ in a fixed neighborhood of $-l\alpha$.
Take $\varphi(v)$ supported inside this interval, of the same Gevrey
order, such that $\sum_{k\in\Z}\varphi(v+2k\lambda)=1$.
For example normalize a cutoff equal to one on a central interval of
length $2\lambda$ by its periodized sum. Use a separate such cutoff for
each piece. All multiplier evaluations below are inside compact subsets
of \eqref{eq:chartplus}, with zero extension outside the supports.

Fix an output site $t'$ of the target. For a single piece its contribution
to $(u'_{n'}(J')V_m F)_{t'}$ is exactly
\begin{equation}\label{eq:forward-reorder}
 g(P)\sum_{i+M=t'} g(M)\varphi(v)
       \sum_j A^{(n)}_{ij}\,\mathcal F_{M,v}(j\alpha)F_j,
 \qquad v=i\alpha-M ,
\end{equation}
where the input multiplier is the two-periodic function
\[
 \mathcal F_{M,v}(x)=
 \sum_{N\equiv M-P\ (2)} \chi_*(x-N)\mathcal D(x-N,v;d).
\]
To justify the reordering, start with a target coefficient from $j+N$
with index $0\le k'\le n'$. For $M\equiv N+P\pmod 2$ set $i=t'-M$,
$L=(N+P-M)/2$, $k=k'-L$. As $M$ varies the values of $v$ are spaced by
$2\lambda$. Their $\varphi$ weights sum to one.
On the support, $\xi=\lambda k-k'>-\lambda$ implies $k\ge0$.
The condition on $d-\xi$ gives $n-k\ge0$ as well. Conversely a legal
source index $k$ could give $k'<0$. Then $\xi\in1+\lambda\Z_{\ge0}+
\Z_{\ge0}$, so the factor $1/D(\xi)$ vanishes. The other end $k'>n'$
is handled by $d-\xi$. These are precisely the extra terms, and the
sign left by \eqref{eq:Dkernel} after multiplication by $g(N)$ is
$g(P)g(M)$. This proves \eqref{eq:forward-reorder}, including zero entries.

Expand $\mathcal F_{M,v}(x)$ in $\e^{\ii\pi h x}$. Its Fourier
coefficients are bounded uniformly by $C\e^{-c|h|^\rho}$ since $M$
only affects a parity and the analytic factors range over compact
regular sets. By Proposition~\ref{prop:scat} we can replace the inner
sum in \eqref{eq:forward-reorder} by
\begin{equation}\label{eq:free-values}
 u_n(E) F_i \begin{cases}
    \mathcal F_{M,v}(i\alpha+P),&l=0,\\
    \mathcal F_{M,v}(-i\alpha-\alpha+P),&l=1 .
 \end{cases}
\end{equation}
The resulting error in \eqref{eq:seminorm} is at most
$C Q^{-\sigma_0}D_E+C Q^{-10}D_E$ up to a negligible free tail.
Indeed for each harmonic the outer reindexing and multiplication has
bounded row and column multiplicity, since $v$ is bounded. Its norm
is at most a constant times the uniform coefficient bound. The finite
harmonic sums pass to the limit for fixed $Q,r$ by absolute convergence
and boundedness of $A,B$. This justifies applying the estimate even
though the Fourier coefficients depend on the output.

The argument sent to $\chi_*$ in \eqref{eq:free-values} is congruent
to $v$ or $-v-\alpha$ modulo $2$, respectively. First set $d=-l\alpha$
in the factor $\mathcal D$. All translates except the exact indicated
argument vanish by \eqref{eq:Dlimit}. For that argument
$\varphi(v)=1$ whenever the piece is nonzero. Indeed for $l=0$, changing
$v$ by $\pm2\lambda$ violates one of the first two strict inequalities of
\eqref{eq:chartplus}. For $l=1$ it violates one of the last two.
Restoring $d$ costs at most $C|\delta|$ in each scalar multiplier,
including at the edges of the smooth supports. On summing the pieces
one obtains $\chi_m(v)$ or $\chi_m(-v-\alpha)=(-1)^m\chi_m(v)$.
This proves \eqref{eq:forward}.

\subsection{Reverse change of frequency}
Suppose the good set is on the $\alpha'$ side. The argument must be
applied to approximate eigenvectors on that side. Taking the adjoint
of \eqref{eq:forward} alone would give no such estimate.
The position $r'=r+P$ satisfies $0<r'<Q'=Q+p_Q$ for the numerator
$p_Q$ corresponding to $Q$, by monotonicity of the nearest integer to
$j\alpha$ as a function of $j$. Also $r'\alpha'-P=\delta/\lambda$.
Thus the source hypothesis of Proposition~\ref{prop:scat} holds at
$\alpha'$ after a possible decrease of $\eta$.

Use $u_n(J)V_m^*$, now at a fixed output $i$. There is an exact
reordering, for each piece, of the form
\begin{equation}\label{eq:reverse-reorder}
 g(P)\sum_M g(M)\varphi(v)
       \sum_{j'} A^{\prime(n')}_{i+M,j'}\,
                  \mathcal F^{\leftarrow}_{M,v}(j'\alpha')F'_{j'},
 \qquad v=i\alpha-M ,
\end{equation}
where
\[
 \mathcal F^{\leftarrow}_{M,v}(x)
 =\sum_{N\equiv M-P\ (2)}
       \chi_*(\lambda(x-N))\,\mathcal D(\lambda(x-N),v;d)^{-1}.
\]
Indeed $j=j'-N$ gives $y=j\alpha-N=\lambda(j'\alpha'-N)$.
The spacing of $v$ for each parity is now $2$. For the reciprocal
multiplier use the inequalities
\begin{equation}\label{eq:chartminus}
 \xi<1,\qquad d-\xi<1,\qquad Z+d>-\lambda,\qquad Z<1 .
\end{equation}
The center of an interval of length $2$ can be taken strictly between
$\max(y+d-1,1-2\lambda-d-y)$ and $\min(y+1-d,1+d-y)$,
with the same four margins as before. Take the pieces and period-$2$
partition weights accordingly. Starting with a legal source $k$ gives
$k'=\lambda k-\xi>-1$ and $n'-k'>-1$. For a legal target $k'$ giving
$k<0$, one has $\xi\in-\lambda-\lambda\Z_{\ge0}-\Z_{\ge0}$, so
$D(\xi)=0$ in the reciprocal multiplier. Similarly if $k>n$.
This proves \eqref{eq:reverse-reorder} with the same sign computation.

Apply the target version of \eqref{eq:low}--\eqref{eq:high}. The free
arguments for $y$ are now $v$ or $-v-\alpha$ modulo $2\lambda$.
Indeed $\lambda((i+M)\alpha'-M)=v$ and
$\lambda\alpha'=\alpha$. In \eqref{eq:Dlimit} the nonzero translates
make $1/\Phi$ vanish. At the desired value, $\varphi(v)=1$ as
$v\pm2$ violate the corresponding pair of strict conditions in
\eqref{eq:chartminus}. This proves
\begin{equation}\label{eq:reverse}
 \mathfrak n'_{E'}\!\left(u_n(J)V_m^*
    -g(P)(-1)^{ml}u'_{n'}(E') V_m^*\right)
       \le C Q^{-c_1}\|B'_{r'}(E')\| .
\end{equation}
As before, a smaller $\eta$ keeps the error exponent fixed.

\subsection{One match for every scale}
\begin{proof}[Proof of Proposition~\ref{prop:pair}]
Decrease $\eta$ to be less than $c_1/2$. For fixed $Q$ there are
at most $C Q^\eta$ positions in \eqref{eq:return}, by
\eqref{eq:best}. Fix $E\in\mathcal G$ on the $\alpha$ side.
By \eqref{eq:frame} one can take a sequence of unit approximate
eigenvectors $F$ and a subsequence along which one and the same $m$
satisfies $\|V_m F\|\ge c'>0$. For an arbitrary finite collection of
denominators form the sum over these positions of the functions of $E'$
\[
 Q^{c_1}
 \frac{\big\|B'_{r'}(E')-
      g(P)\operatorname{diag}(1,(-1)^m)B_r(E)\big\|^2}{\|B_r(E)\|^2}.
\]
Integrate this sum against the normalized spectral measure of $J'$
at $V_mF$. By \eqref{eq:forward} its limiting upper bound is at most
$C\sum_Q Q^{\eta-c_1}<\infty$, where the sum is over all denominators.
The minimum on the target spectrum is bounded by this number, uniformly
in the finite collection. Taking increasing collections and using
compactness gives a single $E'$ satisfying all estimates with
$c=c_1/2$ and $\epsilon_*=(-1)^m$. The constants are uniform on
$\mathcal G$. The other direction follows by the same argument
with \eqref{eq:reverse} and the second inequality of \eqref{eq:frame}.
For sufficiently large $Q$ the two normalizing norms are within a factor
of two by the triangle inequality. The conditions \eqref{eq:pair}
define a closed relation in the product of compact sets, as required.
\end{proof}

We will repeatedly include $r=q$ itself by using the next denominator
$Q$ in \eqref{eq:return}. The proposition does not require uniform bounds
on the operator norms of the individual near-return polynomials.

%% file: 06-regular.tex
\section{Sampling at regular denominators}\label{sec:regular}

From here on a pair of energies is always as in Proposition~\ref{prop:pair}.
We choose common indices for the two frequencies. The selection is made
using $\alpha$, even when the good set is on the other side.

\subsection{Selection and small divisors}
Call an index $i$ \emph{large} if
\begin{equation}\label{eq:large}
 Q/q\ge(\log(2q))^8,\qquad q=q_i,\quad Q=q_{i+1}.
\end{equation}
Call it \emph{regular} if there is no large index in
\[
 i-\lceil\sqrt{\log(2q_i)}\rceil\le h\le i+8,\qquad h\ge1.
\]
The selected indices are the union of these two classes. The corresponding
denominators are also called large or regular, referring to their indices.

\begin{lemma}\label{lem:selection}
There are arbitrarily large selected indices. If $q=q_i$ and $R=q_k$
correspond to successive selected indices and $Q=q_{i+1}$, then
\begin{equation}\label{eq:spacing}
 \log(R/Q)=o(\log Q).
\end{equation}
For regular $q$, also $\log(R/q)=o(\log q)$.
The assertions hold for the corresponding primed denominators.
\end{lemma}
\begin{proof}
If only finitely many indices are large, every sufficiently late index
is regular since the denominators then grow by at most powers of their
logarithms. More explicitly, after the last large index the increments
of $\log q_i$ are at most $8\log\log(2q_i)$, so
$i/\sqrt{\log(2q_i)}\to\infty$. If $k-i>10$, the unselected index
$k-9$ has a large index in its test interval. It can only be at or before
$i$. Thus $k-i\le 9+\lceil\sqrt{\log(2R)}\rceil$. Every step from $Q$ to
$R$ is small, so $\log(R/Q)\le C\sqrt{\log(2R)}\log\log(3R)=o(\log R)$.
This implies \eqref{eq:spacing}. The extra step when $q$ is regular is
small as well. Corresponding denominators have ratio in $[1,2]$.
\end{proof}

We establish arithmetic bounds for a regular denominator. In this
subsection the notation can refer to either frequency. In particular
the classification at the primed frequency is inherited from the unprimed
one. The next eight ratios are bounded by fixed powers of $\log(2q)$.
A fixed number of preceding ratios are also eventually bounded by such
powers. By \eqref{eq:best} and Fibonacci growth it follows that
\begin{equation}\label{eq:regmin}
 \min_{1\le j\le 4q}\dn{j\alpha}\ge q^{-1-o(1)}.
\end{equation}
For each fixed $H$, every $0<d<q$ with $\dn{d\alpha}\le H/q$ satisfies
\begin{equation}\label{eq:regsep}
 d\ge q^{1-o(1)}.
\end{equation}
In fact choose a fixed $k$ with $q_{i-k}<q/(4(H+1))$ by Fibonacci
growth. The lower bound for a smaller $d$ follows from
\eqref{eq:best} at $q_{i-k}$. Thus $d\ge q_{i-k}=q^{1-o(1)}$.

\begin{lemma}\label{lem:cot}
For a regular denominator one has
\[
 \max_{0\le a\le b<q}\left|
       \frac{\pi}{q}\sum_{j=a+1}^{b} \cot(\pi p j/q)\right|=o(\log q).
\]
\end{lemma}
\begin{proof}
Let $\beta_q$ be $p^{-1}\pmod q$ divided by $q$.
For every fixed $h\ge1$, $d=q\dn{h\beta_q}$ is a positive integer
for large $q$, with $\dn{d\alpha}\le(h+1)/q$.
Hence $\dn{h\beta_q}\ge q^{-o(1)}$ by \eqref{eq:regsep}.
For every fixed $\epsilon>0$ the points $\{j\beta_q\}$ for
$1\le j\le u$ have discrepancy $o(1)$ uniformly for $q^\epsilon\le u\le q$.
Indeed each fixed nonzero Fourier average tends uniformly to zero by
the geometric sum estimate. Approximate intervals with endpoints in a
fixed fine grid from above and below by continuous functions and then
by trigonometric polynomials. Let the grid size go to zero. This also
applies to $-\beta_q$.

Pair the positive and negative residues modulo $q$. The sum in the
statement becomes
\[
 \sum_{1\le j<q/2} \frac{\pi}{q}\cot(\pi j/q)
 \left(\one_I(\{j\beta_q\})-\one_I(\{-j\beta_q\})\right),
 \qquad I=(a/q,b/q].
\]
The weights decrease and are at most $1/j$. The part through $q^\epsilon$
has modulus at most $\epsilon\log q+C$. For the rest, summation by
parts and the discrepancy estimate give $o(\log q)$ uniformly in
$I$. Let $\epsilon$ tend to zero.
\end{proof}

\subsection{Bounds at one denominator}
Put $\Delta=q\theta-\pi p$. Uniformly on regular denominators we have
\begin{align}
 |d_{q-1}|&=q^{1+o(1)},&
 \max_{0\le k<q}\prod_{h=1}^k|s_{q-h}/s_h|&\le q^{o(1)},
 \label{eq:regprod}\\
 \max_{0\le j<q}|A_j(z)|&\le q^{o(1)}
       \quad (|z|\le C_1/q),&
 \|T_l(z)\|&\le q^{o(1)}\quad (1\le l\le q).
 \label{eq:regT}
\end{align}
In the last bound the same restriction on $z$ is understood, and $C_1$
is an arbitrary fixed constant. Here $A_j(z)$ is the product in the
proof of Lemma~\ref{lem:small}.

To see all three product estimates, write
$h\theta=\pi ph/q+h\Delta/q$, where $|h\Delta/q|\le\pi/q$.
Single out the $O_{C_1}(1)$ terms whose signed residue $ph$ modulo
$q$ has modulus bounded by a large constant depending on $C_1$.
For these terms the unshifted rational and irrational sines have modulus
between $c/q$ and $C/q$ by \eqref{eq:best}, and every shifted numerator
is $O(1/q)$. On the rest, for $|w|\le(C_1+2\pi)/q$ and signed residue $t$,
\[
 \log\left|\frac{\sin(\pi ph/q+w)}{\sin(\pi ph/q)}\right|
    =\Re(w)\cot(\pi ph/q)+O_{C_1}(t^{-2}).
\]
The error is summable. For $d_{q-1}$ the linear term is weighted by
$h/q$, so use Lemma~\ref{lem:cot} with one summation by parts and the
rational product $q$. For the second product of \eqref{eq:regprod},
use $|s_{q-h}|=2|\sin(h\theta-\Delta)|$ and subtract the two expansions.
For $A_j$ subtract similarly with shift $z$. In both cases the linear
coefficient is constant in $h$, and removal of the bounded list of
residues costs $O_{C_1}(1)$. This proves the product bounds even if an
omitted shifted numerator is zero. Formula \eqref{eq:Tentries} and
$R_q\le Cq\log(2q)$ give the matrix bound.

It follows that
\begin{equation}\label{eq:regend}
 \|u_q(J)\|+\|u_{q-1}(J)\|\le q^{o(1)} .
\end{equation}
Indeed \eqref{eq:ck} gives $\mathcal C_q\le q^{o(1)}$, and
$|s_q|\ge q^{-1-o(1)}$ by \eqref{eq:regmin}. Thus $|d_q|\ge q^{-o(1)}$
and $\|P_q(J)\|\le(2+\mathcal C_q)^2$. For $u_{q-1}$ use
\eqref{eq:remove-last} and the second part of \eqref{eq:ck}. At fixed
column $j$ the arguments of the last sine in \eqref{eq:remove-last}
are $(j-k+q)\theta$ for $0\le k<q$. Their sum of truncated inverse moduli
is $O(q\log(2q))$ by separation. At fixed row $i=j+q-1-2k$ the arguments
are $(i+1+k)\theta$, with the same bound. The absolute row and column
sums are therefore at most $q^{o(1)}$, giving \eqref{eq:regend}.

\subsection{Local solutions and samples}
\begin{lemma}\label{lem:forward-window}
For a regular $q$, a real $z$ with $|z|\le C_1/q$, and $l\le q$,
any solution on the interior of $\win l$ satisfies
\begin{equation}\label{eq:sample-one}
 S_l(E)(|\psi_0|^2+|\psi_{-1}|^2)\le q^{o(1)}
                     \|\psi|_{\win l}\|^2 .
\end{equation}
If in addition $|b_j(z)|\ge q^{-1-o(1)}$ for $1\le j<l$, then there
are two energy-independent matrices $D_1,D_2$ of norm at most $q^{o(1)}$
from $\R^q$ to $\R^l$ such that
\begin{equation}\label{eq:forward-window}
 \psi|_{[0,l)}=(\psi_0 D_1+\psi_{-1}D_2)u^{[q]}(E).
\end{equation}
This last statement only requires the recurrence from site $0$ through
$l-2$. All estimates are uniform if the lower bounds are uniform.
\end{lemma}
\begin{proof}
The first assertion follows from \eqref{eq:analysis} and
\eqref{eq:regT}. For the second, view the forward initial value problem
as a polynomial-valued map of the two data. Its two columns of solutions
are polynomials in $E$ of degree at most $l-1$, with coefficients analytic
in the angle wherever the forward noncentral edges do not vanish.
Represent each in the fixed basis $u_0,\dots,u_{l-1}$. The resulting
matrices are the two blocks of the forward rows of $T_l^{-t}$ away
from all noncentral zeros, by \eqref{eq:analysis}.

Take a circle about $z$ of radius $q^{-1-o(1)}$, small enough that no
forward zero occurs on or inside it. Its radius can be chosen so that
every point of the circle has distance at least $q^{-1-o(1)}$ from the
real zeros of the backward noncentral edges as well. Indeed these zeros
are spaced by at least $\pi/(2q)$ modulo $\pi$. Start with a radius
$r_0\le 1/(100q)$ smaller than a quarter of the forward zero distances,
of the stated size. In $[r_0/2,r_0]$ avoid a neighborhood of radius
$r_0/10$ of the distance to the only possible nearby backward zero.
On this circle row and column sums of $|K_l|$ are at most $q^{o(1)}$.
For each sign of the index the denominators in a row or column are
drawn without repetition from a separated list, and their absolute
inverse sum is at most $q^{1+o(1)}$, while $|b_0|=O(1/q)$.
The index zero gives the removable quotient $1$.
Equations \eqref{eq:inverse} and \eqref{eq:regT} give the desired
norm bound on the circle. Apply the maximum modulus principle to
scalar matrix elements between arbitrary unit vectors, using analyticity
of the forward blocks inside. Extend the matrices by zero columns to
length $q$. This proves \eqref{eq:forward-window}.
\end{proof}

Applying \eqref{eq:forward-window} to $u$ at site $q$ with $l=q$ gives
\begin{equation}\label{eq:regdouble}
 S_{2q}\le q^{o(1)} S_q
\end{equation}
on the whole spectrum, by \eqref{eq:regmin} and \eqref{eq:regend}.
In moving the center one subtracts an integer multiple of $\pi$ from
$q\theta$, using alternating signs if necessary. These changes are
independent of the energy.

\begin{lemma}\label{lem:regular-samples}
Let $q$ be regular, let $N>q$ be a denominator with $\log N=O(\log q)$
and assume $S_{2N}\le N^{o(1)}S_N$ at the energies under consideration.
Take
\[
 \cR=\{0\le r<N:\dn{r\alpha}\le 2/q\}.
\]
Then
\begin{equation}\label{eq:regular-samples}
 S_N(E)=q^{o(1)} S_q(E)\sum_{r\in\cR}\|B_r(E)\|^2 .
\end{equation}
The corresponding primed estimate uses exactly
$\cR'=\{r+P_r:r\in\cR\}$, with $P_r$ nearest to $r\alpha$,
assuming the analogous bound at $N'$. On either side the cuts together
with the terminal point partition the interval into segments of length
at most the corresponding $q$, and at least $q^{1-o(1)}$.
Each segment admits \eqref{eq:forward-window} at its left end,
up to fixed diagonal signs.
\end{lemma}
\begin{proof}
Temporarily include $N$ to form segments. The angular condition holds at
$N$ by \eqref{eq:best}. Every $q$ consecutive integers have an orbit
point within $3/(2q)$ of zero, by comparison to a shifted uniform grid.
Thus gaps are at most $q$. A gap below $q$ has its angle within $4/q$
of an integer, giving the lower bound by \eqref{eq:regsep}.
In the primed list any such gap $d$ becomes $\lambda d+O(1/q)$, while
$q'=\lambda q+O(1/q)$. Hence the new gap is positive and at most $q'$
by integrality. The terminal point becomes $N'$.
In either model every interior edge of a segment has modulus at least
$c/q$. This is clear for the first. In the second, a missed position $j'$
with $\dn{j'\alpha'}<1/(2q')$ would give, for the nearest integer $M$,
$j=j'-M$ and $|j\alpha-M|=\lambda|j'\alpha'-M|<2/q$.
The order relative to the two neighboring cuts is preserved under this
inverse operation. Indeed differences are divided by $\lambda$ with
an error $O(1/q)$, so distinct positions retain strict order. This
contradicts the definition of $\cR$.

Apply \eqref{eq:forward-window} on each segment to get the upper bound.
For the other direction, at each cut except the added terminal point
apply \eqref{eq:sample-one} with radius $q$. The overlap multiplicity
is $q^{o(1)}$ by the spacing just proved. The solution is zero on the
negative half-line, and the total mass up through the last window is at
most $S_{2N}$. This proves the opposite bound, with the same reasoning
on the primed side. The terminal point is never sampled.
\end{proof}

%% file: 07-large.tex
\section{Sampling across a large continued-fraction entry}\label{sec:large}

Let $q$ correspond to a large index and use
\[
 B_*=\frac1{|q\alpha-p|}\in(Q,Q+q),\qquad
 A_*=\frac{B_*}{q},\quad M=\lceil(\log(2q))^4\rceil .
\]
We initially work with one frequency. In the estimates below it suffices
that $Q/q\ge c(\log(2q))^8$ for any fixed $c>0$, and
$Q\le C_\alpha q^\tau$. This includes the primed data. Here the ratio
$Q/q$ may be a power of $q$, so a partition into $Q/q$ pieces would
be too costly for the last part of the proof.

\subsection{A block equation with a slowly varying coefficient}
For rational angle $\theta_0=\pi p/q$, set
\[
 g^0(y)=\prod_{h=1}^q2\sin(y+h\theta_0)=2\zeta\sin(qy),\qquad
 \zeta\in\{-1,1\}.
\]
The product identity follows from \eqref{eq:product} by continuity
or from the $q$ equally spaced zeros modulo $\pi$.
Define a self-adjoint $q$-step operator, using the true angle in its arguments, by
\[
 \mathcal W(y)e_j=g^0(y+j\theta)e_{j+q}
                         +g^0(y+(j-q)\theta)e_{j-q}.
\]
We have the approximation
\begin{align}
 \mathcal E(y)&=P_q(J(y))-\mathcal W(y),\nonumber\\
 \sup_{y\in\R}\big(\|\mathcal E(y)\|+q^{-1}\|\partial_y\mathcal E(y)\|\big)
     &\le C\log(2q)/A_* .\label{eq:approx}
\end{align}
Indeed the nonextreme diagonals have norm sum bounded by
$\mathcal C_q(2+\mathcal C_q)$ by \eqref{eq:binomial}.
In \eqref{eq:product}, the two extreme harmonics change by at most
$Cq|\Delta|\le C/A_*$ from the rational ones, while the remaining
harmonics have absolute coefficient sum $\mathcal C_q$.
Use \eqref{eq:cq} for the first bound in \eqref{eq:approx}.
The derivative bound follows by Bernstein's inequality on matrix
elements between arbitrary unit vectors, since the degree in $y$ is at
most $q$. The estimate of the nonextreme coefficients is also used for
large entries in \cite[Section 6]{LY}.

We describe a fixed change of signs on the blocks of length $q$.
If necessary replace $\alpha,p$ in this block calculation by
$\alpha+1,p+q$ so that $pq$ is even. Indeed if $pq$ is odd then $q$ is
odd and this change makes $p+q$ even. The edge factors acquire $(-1)^j$,
implemented by diagonal signs on the line. The monic polynomials and
the absolute values of the solution are unchanged. All product and
approximation estimates above are unchanged as well.

Use blocks $[mq,(m+1)q)$ for $m\in\Z$. The operator
$P_q(J)$ has bandwidth $q$. For the sequence $u(E)$ extended by zero
on the left, the equation $P_q(J)u=P_q(E)u$ therefore gives, in block
coordinates,
\begin{equation}\label{eq:block}
 C_m U_{m+1}+D_m U_m+C_{m-1}^*U_{m-1}=w U_m,\qquad
 D_m=D_m^*,\quad w=P_q(E).
\end{equation}
We include in $U_m$ the change of signs specified next.
The forward entries of $\mathcal W(0)$ from block $m$ to block $m+1$
are diagonal, equal at position $0\le j<q$ to
\[
 d_j^*\,2\sin\big(\pi(m+j/q)/A_*\big),\qquad
 d_j^*=\zeta\sgn(\Delta)(-1)^{pj}.
\]
Conjugate block $m$ by $\mathcal D^m$ where
$\mathcal D=\operatorname{diag}(d_j^*)$. This removes these fixed signs.
Set $B_m^*=2\sin(\pi(m+1)/A_*)$, $E_m=C_m-B_m^*I$. We claim
\begin{align}
 \|D_m\|+\|E_m\|&\le C\log(2q)/A_*,\nonumber\\
 \|D_{m+1}-D_m\|+\|E_{m+1}-E_m\|
                       &\le C\log(2q)/A_*^2.\label{eq:slow}
\end{align}
Before the conjugation, consecutive translated compressions of the
error in \eqref{eq:approx} have phase difference $\pi p+\Delta$.
The first part gives the factor $(-1)^{pq}=1$ by parity of $P_q$
and of $g^0$ under this phase shift. The second part costs
$C|\Delta|q\log(2q)/A_*$. This is the asserted difference bound.
It survives conjugation because if $p$ is even then $\mathcal D$ is scalar,
and if $p$ is odd then $q$ is even and both operators preserve parity
of the site. In either case all the error blocks commute with $\mathcal D$.
An adjacent block thus acquires just one fixed factor $\mathcal D$.
Finally, replacing $j/q$ by $1$ in the displayed sine costs $O(1/A_*)$,
with first difference $O(1/A_*^2)$. This proves \eqref{eq:slow}.

\begin{lemma}\label{lem:central}
On both sides of every matched triple, at every sufficiently late
large index,
\begin{equation}\label{eq:center}
 |P_q(E)|\le C\log(2q)/A_*,\qquad \|B_q(E)\|\le C\log(2q),\qquad
 S_{2q}(E)\le C\log^2(2q)\,S_q(E).
\end{equation}
\end{lemma}
\begin{proof}
Start on the good side with \eqref{eq:good}. By \eqref{eq:approx},
$|w|\le5$ on the spectrum. If $A_*|w|>C_1\log(2q)$ with $C_1$
sufficiently large, take $m_*=\lfloor c_1 A_*|w|\rfloor$ with $c_1$
small. For $0\le m<m_*$ all three block norms on the left of
\eqref{eq:block} are at most $|w|/8$ by \eqref{eq:slow} and the bound
on the sine near zero. The solution vanishes in the preceding negative
block. Hence $\|U_{m+1}\|\ge6\|U_m\|$ by induction. The blocks through
$m_*$ fit in $[0,Q)$ by the choice of $c_1$, and $\|U_0\|\ge1$.
Thus $6^{2m_*}\le S_Q(E)\le C_*Q^{C_*}$. This gives
$A_*|w|\le C\log(2q)$ on using finite type.

By \eqref{eq:rq}, $|d_{q-1}|\asymp q$ and $|d_q|\asymp 1/A_*$.
The first estimate on $w$ now gives $|u_q(E)|\le C\log(2q)$.
Also $\|u_{q-1}(J)\|\le C\log(2q)$ by the proof of
\eqref{eq:regend}, since the products in \eqref{eq:ck} are bounded by
$\exp(C\log(2q)/A_*)=O(1)$. Apply Proposition~\ref{prop:pair} at
$r=q$ with cutoff $Q$, using the direction from the good side.
It gives the same bounds on the two endpoint values on the other side,
and hence the bound on its monic polynomial as well.
Finally \eqref{eq:window} at the center $q$ with radius $q$ applies
since $|\Delta|R_q\le C\log(2q)/A_*$. It gives the last estimate.
\end{proof}

\subsection{Two-step cancellation}
The following calculation applies to matrices of arbitrary block size.
Let $L_*=C_2\log(2q)$, where $C_2$ is large enough to absorb all
constants in \eqref{eq:slow} and \eqref{eq:center}. Define
\[
 k_m=\dist(m+1/2,A_*\Z),\qquad
 t_m=2|\sin(\pi(m+1/2)/A_*)|\asymp k_m/A_* .
\]
Consider blocks for which $m+1/2$ is in a single component of
$\R\setminus A_*\Z$ at distance at least $M$ from the endpoints.
The sign of the sine there is denoted by $\epsilon$.
We have $M\gg L_*^2$ and $A_*\gg M$ as $q\to\infty$.
In this component use
\[
 Z_m=\sqrt{t_m}\,U_m,\qquad
 \widehat C_m=\epsilon C_m/\sqrt{t_m t_{m+1}}=I+R_m,\qquad
 F_m=\epsilon(w I-D_m)/t_m .
\]
The adjacent indices involved below remain in the component, since
the distance allowance $M$ tends to infinity. The estimates are
\begin{align}
 \|R_m\|+\|F_m\|&\le C L_*/k_m,\nonumber\\
 \|R_{m+1}-R_m\|+\|F_{m+1}-F_m\|&\le C L_*/k_m^2 .\label{eq:normalized}
\end{align}
Indeed $|t_{m+1}-t_m|\le C/A_*$ and
\[
 \frac{|B_m^*|}{\sqrt{t_m t_{m+1}}}
    =\left(1-\frac{\sin^2(\pi/(2A_*))}{\sin^2(\pi(m+1)/A_*)}\right)^{-1/2}
    =1+O(k_m^{-2}).
\]
For the error terms use \eqref{eq:slow}, dividing the first differences
by quantities of order $k_m/A_*$ and differentiating the scalar
normalizations by a first difference. The resulting bounds are
$C L_*/(A_* k_m)+ C L_*/k_m^2$, as required.

In the coordinates $X_m=(Z_m,\widehat C_{m-1}^* Z_{m-1})^t$ the
normalized recurrence is $X_{m+1}=T_m X_m$ with
\begin{align*}
 T_m&=\begin{pmatrix}\widehat C_m^{-1} F_m&-\widehat C_m^{-1}\\
                            \widehat C_m^*&0\end{pmatrix}
       = J_0+H_m+O(L_*^2/k_m^2),\\
 J_0&=\begin{pmatrix}0&-I\\I&0\end{pmatrix},
 & H_m&=\begin{pmatrix}F_m&R_m\\R_m^*&0\end{pmatrix}.
\end{align*}
Here $F_m$ and hence $H_m$ are self-adjoint even when $C_m$ is not.
By \eqref{eq:normalized},
\[
 T_{m+1}T_m=-I+J_0H_m+H_mJ_0+O(L_*^2/k_m^2).
\]
The first-order term is skew-adjoint. Thus in the squared norm its
cross term with $-I$ vanishes, and
\[
 (1-C L_*^2/k_m^2)\|X_m\|^2\le\|X_{m+2}\|^2
                    \le (1+C L_*^2/k_m^2)\|X_m\|^2 .
\]
On the indicated blocks in one component the sum of $L_*^2/k_m^2$
is at most $C L_*^2/M$. The one-step matrices and their inverses are
uniformly bounded by \eqref{eq:normalized}. It follows that the norms
of all $X_m$ there are comparable with absolute constants.
If $i$ is the first such block, then
$\|X_i\|^2\le C(M/A_*)(\|U_i\|^2+\|U_{i-1}\|^2)$ and
$\sum_m 1/t_m\le C A_*\log(2A_*)$ on these blocks. Hence
\begin{equation}\label{eq:strip}
 \sum_m\|U_m\|^2\le
   C M\log(2A_*)\big(\|U_i\|^2+\|U_{i-1}\|^2\big).
\end{equation}
We have never inverted a block close to a zero of the slow sine.

\subsection{The sampling set near the zeros}
Let $N\ge Q$ be any later denominator. Take a set of cuts satisfying
\begin{equation}\label{eq:wide-cuts}
 \{0\le r<N:\dn{r\alpha}\le 6 M/B_*\}
 \subseteq\cR\subseteq
 \{0\le r<N:\dn{r\alpha}\le20 M/B_*\}.
\end{equation}
Write $X\asymp_{\log}Y$ if the ratio is between
$(\log(2q))^{-C}$ and $(\log(2q))^C$ for a fixed $C$.

\begin{lemma}\label{lem:large-samples}
For energies satisfying \eqref{eq:center},
\begin{equation}\label{eq:large-samples}
 S_N(E)\asymp_{\log} S_q(E)\sum_{r\in\cR}\|B_r(E)\|^2 .
\end{equation}
The intervals $[r,r+q)$ for $r\in\cR$ are disjoint and contained in
$[0,N)$. Their union $\mathcal U$ satisfies
\begin{equation}\label{eq:capture}
 \sum_{j\in\mathcal U}|u_j(E)|^2\ge(\log(2q))^{-C}S_N(E),\qquad
 \#\cR\le C M(1+N/Q).
\end{equation}
On each of these intervals there is a representation
\eqref{eq:forward-window} with $l=q$, with norms bounded by an
absolute constant.
\end{lemma}
\begin{proof}
Put $\sigma=\sgn(q\alpha-p)$. As $\alpha=p/q+\sigma/(qB_*)$, the
right-hand condition of \eqref{eq:wide-cuts} amounts to
\begin{equation}\label{eq:lattice}
 |r-hB_*|\le20 M q,\qquad pr+\sigma h\equiv0\pmod q,\qquad
 \dn{r\alpha}=|r-hB_*|/(qB_*)
\end{equation}
for a unique $h\in\Z$. Indeed take $h=\sigma(qP_r-pr)$ with $P_r$
nearest to $r\alpha$. The converse follows by the congruence and
$20M/B_*<1/2$. Each $h$ gives a progression of spacing $q$, and
different strips are separated by $B_*-40 M q>3q$. The terminal
point $N$ itself lies on such a progression within $2q$ of its center
$h_*B_*$, since $\dn{N\alpha}\le1/N$ and $B_*/N\le2$.
Here $h_*\ge1$ and $0\le h\le h_*$ for the cuts.
This proves the count in \eqref{eq:capture}, disjointness, and
containment up to the terminal point. Moreover all sites of $[0,N)$
within $3 M q$ of any center $hB_*$ are covered. Indeed take the
preceding point of the indicated progression, including the site
itself when possible. Its distance to the center is at most
$(3M+1)q$, so it belongs to the required inner set of
\eqref{eq:wide-cuts}. At the first center the progression contains $0$,
and at the last it contains $N$.

For each cut the local angle has modulus at most $20\pi M/B_*$
after subtracting a multiple of $\pi$. Its product with $R_q$ is
$O(M\log(2q)/A_*)=o(1)$. Equations \eqref{eq:analysis} and
\eqref{eq:small} give the forward matrix representation and
\[
 \sum_{j=r-q}^{r+q-1} |u_j(E)|^2
       \asymp S_q(E)\|B_r(E)\|^2 .
\]
The two-sided windows have overlap at most two and stay in $[0,N)$
except for the zero extension to the left of $0$. Thus the sum of
the right sides is at most $C S_N(E)$.

For each $0\le h<h_*$ apply \eqref{eq:strip} on the blocks whose
centers $q(m+1/2)$ lie between $hB_*$ and $(h+1)B_*$ at least
$Mq$ away from both. These entire blocks are inside $[0,N)$.
The first such block and its predecessor are within $3Mq$ of the
left center, hence belong to $\mathcal U$. These pairs of blocks
are disjoint as $h$ varies. Every site not yet accounted for is within
$3 Mq$ of a center, including the possible final partial block.
We have proved
\[
 S_N(E)\le C M\log(2A_*)\sum_{j\in\mathcal U}|u_j(E)|^2
   \le C' M\log(2A_*)\,S_q(E)\sum_{r\in\cR}\|B_r(E)\|^2 .
\]
Since $\log A_*=O_\alpha(\log q)$ this proves both claims.
\end{proof}

For comparing the two frequencies use on the unprimed side the full
set with threshold $10 M/B_*$. The transformation $r'=r+P_r$ gives
exactly the full set with threshold $10 M/B_*'$ on the primed side,
because $B_*'=\lambda B_*$ and $r'\alpha'-P_r=(r\alpha-P_r)/\lambda$.
The inverse order comparison is the same as in
Lemma~\ref{lem:regular-samples}. Both terminal points correspond.
Since $M'/M\to1$, the primed set satisfies \eqref{eq:wide-cuts}
in its own notation.

%% file: 08-growth.tex
\section{Growth comparison and the local energy scale}\label{sec:growth}

We now combine the sampling estimates. The large-index analysis used
the polynomial bounds on one side to infer \eqref{eq:center} on the
other. No such growth assumption has been made on the other side.

\begin{prop}\label{prop:growth}
Uniformly on the compact relation in Proposition~\ref{prop:pair},
along selected denominators,
\begin{equation}\label{eq:growth}
 \left|\log W_q(E)-\log W'_{q'}(E')\right|=o(\log q).
\end{equation}
In particular both weights lie in $[q,q^{D_*}]$ at sufficiently large
selected indices for some fixed $D_*\ge1$.
\end{prop}

\begin{proof}
For a selected denominator $N$ set
$\Delta_N(E,E')=\log S_N(E)-\log S'_{N'}(E')$.
Fix $0<\vartheta<\eta/8$ for the $\eta$ in
Proposition~\ref{prop:pair}. We show that for every large enough
selected $N$ there is a selected $q<N$ such that
\begin{align}
 c_\tau\log N\le\log q&\le(1-\vartheta)\log N,\nonumber\\
 \sup|\Delta_N-\Delta_q|&=o(\log N),\label{eq:retreat}
\end{align}
with a positive $c_\tau$ depending also on $\vartheta$.

First suppose there is a large index with
\[
 q\le N^{1-\vartheta},\qquad N^{1-4\vartheta}\le Q\le N .
\]
The lower bound for $\log q$ follows from finite type. Apply
Lemma~\ref{lem:large-samples} and its common cut sets to this $q,N$.
Every nonzero cut has $r<N$ and
$\dn{r\alpha}\le 10M/B_*\le N^{-1+\eta}$ for large $N$.
Proposition~\ref{prop:pair} with cutoff $N$ thus compares each pair
of squared norms in the sums with relative error $O(N^{-c})$.
The zero-position vectors both equal $(1,0)^t$. The ratios of sums
have the same relative error, regardless of their size. The remaining
logarithmic loss is $O(\log\log(2q))$, proving \eqref{eq:retreat}.

Otherwise take $q=q_i$ to be the first denominator at least
$N^{1-3\vartheta}$. It is at most $N$ and the step reaching it cannot
be a large index. Hence $q=N^{1-3\vartheta+o(1)}$. This is a regular
index. To check this, suppose that there is a large index in its
defining test interval. Take the nearest such index on either side
where one exists, counting $i$ on the forward side. All intervening
steps are small. On the preceding side the denominator at the end
of the large step is at least $N^{1-4\vartheta}$, since the intervening
logarithmic increase is at most
$C\sqrt{\log(2N)}\log\log(3N)=o(\log N)$. Its starting denominator is
at most $N^{1-\vartheta}$. On the forward side the starting denominator
is between $N^{1-4\vartheta}$ and $N^{1-\vartheta}$ and is strictly
less than $N$, since at most eight intervening steps are small.
Consequently the end is at most $N$, itself a denominator. Both cases
contradict the exclusion of the first alternative.

Apply Lemma~\ref{lem:regular-samples}. The terminal estimate on
$S_{2N}$ holds in both models by \eqref{eq:regdouble} or
\eqref{eq:center}, since $N$ was selected. Now $2/q\le N^{-1+\eta}$
and the same application of Proposition~\ref{prop:pair} proves
\eqref{eq:retreat} with error $o(\log N)$.

For any $\epsilon>0$, beyond a fixed threshold the error in
\eqref{eq:retreat} is bounded by $\epsilon\log N$.
Repeat the reduction until entering the finite initial segment.
The costs sum to at most $(\epsilon/\vartheta)\log N$, and the initial
segment has bounded cost by compactness and $S_l\ge1$. Sending
$\epsilon$ to zero proves $\sup|\Delta_N|=o(\log N)$. The ratio of
corresponding successor denominators lies in $[1,2]$, proving
\eqref{eq:growth}. The polynomial bounds on the weights follow by
\eqref{eq:good}, finite type, and \eqref{eq:growth}. The lower bound
also follows directly from the successor denominators.
\end{proof}

\subsection{Restoring the inner product}
The next estimates use a single side of the relation, with notation
adjusted accordingly. Write $d=|E-F|$. On each sufficiently large
selected layer, in either model, we have uniformly
\begin{align}
 \|B_q(E)\|+\sqrt{S_{2q}(E)/S_q(E)}&\le q^{o(1)},\label{eq:endpoints}\\
 |v_q(E)|+|v_{q-1}(E)|+
      \|v^{[2q]}(E)\|/\sqrt{S_q(E)}&\le Q q^{o(1)}.\label{eq:vbound}
\end{align}
The first follows from \eqref{eq:regend}, \eqref{eq:regdouble} and
\eqref{eq:center}. For the second, $R_{2q}\le Q q^{o(1)}$.
At regular indices this follows from \eqref{eq:regmin} by spacing.
At large indices $2q<Q$ and \eqref{eq:best} at $Q$ gives the bound
$C Q\log(2q)$. Lemma~\ref{lem:small} at angle zero and length $2q$
now bounds the norm of $v^{[2q]}$. To bound its two indicated values,
use \eqref{eq:sample-one} at center $q$ with radius $q$ in the regular
case, or \eqref{eq:window} there in the large case. Only the equation
at sites $1,\ldots,2q-2$ is required, so the failure of the homogeneous
equation at zero for $v$ is immaterial.

Write $\mathcal P_q(E,F)$ for the assertion
\[
 \sum_{j=0}^{q-1}u_j(E)u_j(F)\ge\tfrac12 S_q(E).
\]
There is a choice $H_q=q^{o(1)}$, $H_q\ge1$, such that
\begin{equation}\label{eq:stability}
 d W_q(E)\le H_q^{-1}\quad\Longrightarrow\quad
 \begin{cases}
 \mathcal P_q(E,F),\\
 \displaystyle
 \frac{\|u^{[q]}(E)-u^{[q]}(F)\|}{\sqrt{S_q(E)}}+
 \|B_q(E)-B_q(F)\|\le H_q d W_q(E).
 \end{cases}
\end{equation}
Indeed \eqref{eq:vbound} makes the smallness parameter of
\eqref{eq:local-mass} at most $q^{o(1)}d Q S_q(E)$. Take $H_q$ large
enough to make the relative error less than $1/2$. Then
$\|u^{[q]}(F)\|\le2\sqrt{S_q(E)}$. Apply \eqref{eq:vol} in the two
endpoint rows using \eqref{eq:endpoints} and \eqref{eq:vbound}, and
increase $H_q$ once more. This proves \eqref{eq:stability}.

Conversely, using just the overlap and $Q|s_q|\le 2\pi$,
\eqref{eq:cd} gives
\begin{equation}\label{eq:reset}
 \mathcal P_q(E,F)\quad\Longrightarrow\quad
 d W_q(E)\le4\pi\|B_q(E)\|\,\|B_q(E)-B_q(F)\|.
\end{equation}
Indeed in the determinant one can subtract one column from the other.
These two implications explain why the successor denominator is used
in $W_q$.

%% file: 09-covering.tex
\section{Small inverse images with controlled branching}\label{sec:cover}

We finish the proof in either direction. To keep the argument symmetric,
use the words \emph{source} and \emph{target} for the two sides.
Denominators referred to by $q,Q,R$ here belong to the source,
including when it is $\alpha'$. The selected indices continue to be
chosen using $\alpha$. All estimates on cuts apply on both sides
with the corresponding sets specified in Sections~\ref{sec:regular}
and \ref{sec:large}.

\subsection{A projection estimate}

\begin{lemma}\label{lem:branches}
Fix $\lambda_0>0$, $C_0>\lambda_0$ and $v>0$. Let $q,R$ be
successive selected source denominators such that
$\lambda_0 T\le\log q\le\log R\le C_0 T$ with $T$ large.
Let $\mathcal A$ be any subset of the source good set such that
for every ordered pair $E,F\in\mathcal A$,
\begin{equation}\label{eq:input-branch}
 |E-F|W_q(E)\le\e^{-v T}.
\end{equation}
Then $\mathcal A$ can be covered by $\exp(o(T))$ subsets on each of
which every ordered pair satisfies
\begin{equation}\label{eq:output-branch}
 |E-F| W_R(E)\le\e^{-h(T)},
\end{equation}
where $h(T)=o(T)$ tends to infinity and can be chosen with
$\log H_R=o(h(T))$. The bounds are uniform over these layers and sets.
\end{lemma}
\begin{proof}
We first exhibit a common linear subspace $\mathcal L\subset\R^R$ with
\begin{equation}\label{eq:project}
 \dim\mathcal L\le\e^{o(T)},\qquad
 \|\Pi_{\mathcal L} f_E\|^2\ge\e^{-o(T)},\qquad
 f_E=u^{[R]}(E)/\sqrt{S_R(E)} .
\end{equation}
If the set is nonempty fix $F\in\mathcal A$. By \eqref{eq:stability},
\[
 \|u^{[q]}(E)-u^{[q]}(F)\|\le
       \e^{-vT+o(T)}\sqrt{S_q(E)}.
\]
For regular $q$, take the segments of Lemma~\ref{lem:regular-samples}
up to $R$. Their number is at most $R q^{-1+o(1)}=\e^{o(T)}$
by Lemma~\ref{lem:selection}. For large $q$ take the disjoint intervals
of Lemma~\ref{lem:large-samples}. Their number is at most
$C M(1+R/Q)=\e^{o(T)}$, by \eqref{eq:spacing}. In either case, write
$\mathcal U$ for the union of the indicated intervals. In the regular
case it is $[0,R)$.

On each interval with start $r$, the solution is exactly
\[
     \big(u_r(E)D_{r,1}+u_{r-1}(E)D_{r,2}\big)u^{[q]}(E)
\]
with matrices independent of energy and of norm at most $\e^{o(T)}$.
Here the diagonal signs from translating the center are included.
Take $\mathcal L$ spanned by all $D_{r,i}u^{[q]}(F)$ extended by zero
off their own intervals. Replacing the last column $u^{[q]}(E)$ by
$u^{[q]}(F)$ costs a total squared error at most
\[
 \e^{-2vT+o(T)} S_q(E)\sum_r\|B_r(E)\|^2
        \le\e^{-2vT+o(T)} S_R(E)
\]
by \eqref{eq:regular-samples} or \eqref{eq:large-samples}.
On the other hand the original solution has squared norm at least
$\e^{-o(T)}S_R(E)$ on $\mathcal U$ by \eqref{eq:capture} or full
coverage. Projection only uses this restriction. This proves
\eqref{eq:project}. It is important here that both initial values
are used on every interval.

For $E\ne F$ the full normalized columns satisfy
\begin{equation}\label{eq:gram}
 |\langle f_E,f_F\rangle|\le
 \frac{\e^{o(T)}}{|E-F|\sqrt{W_R(E)W_R(F)}} .
\end{equation}
This is \eqref{eq:cd}, using \eqref{eq:endpoints} at $R$ and the
bound for $|s_R|$ by $2\pi$ divided by its next original denominator.
Split $\mathcal A$ into dyadic ranges $V\le W_R(E)<2V$.
There are $O(T)$ ranges by Proposition~\ref{prop:growth}.
Choose $h=h(T)=o(T)$ tending to infinity such that all the sublinear
logarithms in \eqref{eq:project}, \eqref{eq:gram}, $\log H_R$ and
$\log(2T)$ are $o(h)$. For instance take the geometric mean of $T$
and the maximum of their absolute bounds and $\log(2T)$.

In one range take a maximal $\e^h/V$-separated subset, of cardinality
$m$. It is finite by boundedness. Let $A$ have the corresponding
columns $f_E$. The trace bound and the row sums of the Gram matrix give
\[
 m\e^{-o(h)}
   \le \operatorname{tr}(\Pi_{\mathcal L}A A^*)
   \le\e^{o(h)}\|A^*A\|
   \le\e^{o(h)}(1+m\e^{-h+o(h)}).
\]
Hence $m\le\e^{o(h)}$ by absorbing the last term.
Maximality gives a cover by balls of radius $\e^h/V$. Subdivide
each using intervals of length $\e^{-2h}/V$. This adds at most
$C\e^{3h}$ pieces per ball, giving \eqref{eq:output-branch} and
the required $\e^{o(T)}$ total.
\end{proof}

\subsection{Iteration at a fixed target radius}
\begin{proof}[Proof of Theorem~\ref{thm:tail}]
By Proposition~\ref{prop:liouville} and the reduction in
Section~\ref{sec:intro} we need only treat the two finite-type
frequencies in \eqref{eq:modular}. If the source has positive dimension,
fix $0<s$ smaller than this dimension and restrict an $s$-Frostman
probability to the compact good set of Lemma~\ref{lem:good},
renormalizing it. Call the resulting probability $\sigma$.
Proposition~\ref{prop:pair} supplies a compact relation with full source
projection. Take a Borel selection of a target point and sign, for
example the least target point in the fiber, then the smaller sign
when available. Compactness makes the first function Borel by projecting
its closed sublevel sets, and the sign can be tested in the closed
relation. We bound the mass of balls for the pushforward of $\sigma$.
The estimates hold for the full relation.

Reindex the selected source denominators as $q(j)$ in increasing order,
and write $W_j,\widetilde W_j$ for their weights and those on the target.
In this proof alone the subscript $j$ on a weight denotes this index.
By Proposition~\ref{prop:growth} and Lemma~\ref{lem:selection} there
are constants $D,L\ge2$ such that, on all sufficiently late layers,
\begin{equation}\label{eq:poly}
 q(j)\le W_j,\widetilde W_j\le q(j)^D,\qquad
 \log q(j+1)\le L\log q(j),\qquad
 \log(W_j/\widetilde W_j)=o(\log q(j)).
\end{equation}
The same lower bound applies in the reversed direction since the
denominators are comparable and the source masses grow at least as
a positive power by \eqref{eq:good}. Both weight sequences increase
strictly at fixed energies.

Take $0<b<1/4$ and $0<\lambda_0<b/(10DL)$. For an arbitrary target
ball of radius $\e^{-T}$, group all matches entering it by their sign and
by the integer
\[
 n=\max\{j:\widetilde W_j(\widetilde E)\le\e^{(1-b)T}\}.
\]
Here $\widetilde E$ denotes a target energy. Let $j_0$ be the first
selected index with $\log q(j_0)\ge\lambda_0 T$.
Then $\log q(j_0)\le L\lambda_0 T$, $j_0\le n\le C T$ and
$\log q(n+1)\le L T$ for large $T$. In particular
\begin{equation}\label{eq:last}
  \e^{(1-b)T-o(T)}\le W_{n+1}(E)\le \e^{DL T}.
\end{equation}
From now on all subpower losses on these layers are bounded by
$\e^{o(T)}$ uniformly.

For two matches in the same group and $j_0\le j\le n$ one has
$|\widetilde E-\widetilde F|\widetilde W_j(\widetilde E)\le 2\e^{-b T}$.
Apply \eqref{eq:stability} on the target. At each such position the
relative error of \eqref{eq:pair} is an absolute error $O(q(j)^{-c'})$
for some $c'>0$, by \eqref{eq:endpoints} and the use of the next
denominator as cutoff. The sign matrices for the two pairs are
identical on each layer. Thus the source endpoint difference is at
most $2\e^{-bT+o(T)}+C\e^{-c'\lambda_0 T}$. By \eqref{eq:reset}
there is $v>0$ independent of the group such that
\begin{equation}\label{eq:iterate}
 \mathcal P_{q(j)}(E,F)\quad\Longrightarrow\quad
 |E-F|W_j(E)\le\e^{-v T}\quad(j_0\le j\le n).
\end{equation}
For example, take $v<\min(b,c'\lambda_0)/3$.

For each match mark all $j\in[j_0,n]$ with
$W_{j+1}(E)>\e^{vT/2}W_j(E)$. By monotonicity and \eqref{eq:last}
there are at most $2DL/v$ marks. Further group the matches by this
set of indices. All choices of $n$, signs and marks together cost at
most a fixed power of $T$. Split the source energy interval into
intervals of length $\e^{-2DL\lambda_0 T}$, adding a factor at most
$C\e^{2DL\lambda_0 T}$. On each resulting set the starting assertion
$\mathcal P_{q(j_0)}$ holds for every ordered pair by
\eqref{eq:stability} and \eqref{eq:poly}.

Proceed in increasing order. Once $\mathcal P_{q(j)}$ holds use
\eqref{eq:iterate}. At an unmarked index $j<n$ it immediately gives
$|E-F|W_{j+1}(E)\le\e^{-vT/2}$, hence the next overlap by
\eqref{eq:stability}. At a marked index, or at $j=n$ in all cases,
use Lemma~\ref{lem:branches} with $C_0=L$. Its output implies the
next overlap by the choice of $h(T)$. These subdivisions are needed
only a bounded number of times, so their combined cost is $\e^{o(T)}$.

By \eqref{eq:last} the final source sets have diameter at most
$\e^{-(1-b)T+o(T)}$. There are at most $\e^{2DL\lambda_0 T+o(T)}$
of them. Therefore the pushforward mass of every target ball of
radius $\e^{-T}$ is at most
\[
 C\exp\big(-(s(1-b)-2DL\lambda_0)T+o(T)\big).
\]
The mass distribution principle gives target dimension at least
$s(1-b)-2DL\lambda_0$. Let first $\lambda_0$ and then $b$ decrease
to zero, and let $s$ increase to the source dimension. A zero-dimensional
source already satisfies the resulting inequality. The same argument
with the other source proves equality. The reduction by $L$ and $S$
finishes the proof.
\end{proof}

%% file: 10-references.tex
\clearpage
\phantomsection
\section*{Verification scope}
\addcontentsline{toc}{section}{Verification scope and references}
The core algebra in Lemma~\ref{lem:edge} has been checked separately
in Lean over a field, with the addition law as a hypothesis. The
complex sine addition law has also been checked. Separate scalar files
contain the real Christoffel--Darboux identity, a quantitative overlap
implication and a block-growth inequality. These checks do not cover
the analytic estimates, the simultaneous matching theorem or the final
dimension comparison. No numerical experiment is an assumption of the
argument. The main points for independent scrutiny are the residual
limit in Section~\ref{sub:pole}, the two distinct integer reindexings
in Section~\ref{sec:pair}, uniformity across the two kinds of selected
indices, and the branch count in Lemma~\ref{lem:branches}.

\par\medskip\noindent\textbf{Author contribution and AI use.} Yunkang Wang set the research direction and chose among alternative
approaches at key stages. Generative AI developed the proposed mathematical
arguments and drafted the manuscript. OpenAI Codex prepared this revision.
The main proofs await independent verification.